\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A note on Somos sequences},pdfauthor={Hernandez Juan}}
\usepackage{enumitem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title{A note on Somos sequences}
\author{Hernandez Juan}
\date{November 18, 2026}
\begin{document}
\begin{abstract}
We prove that the standard Somos-\(k\) sequence contains a noninteger
for every \(k\geq8\), and give an explicit bound for its first occurrence.
We classify the three-term Somos recurrences with independent
coefficients and unit initial values whose terms are polynomials in the
coefficients, and determine the possible first denominators.
We also give exact prime-adic valuation formulas for the standard
Somos-4 sequence.
\end{abstract}
\maketitle
\section{Introduction}

For an integer \(k\geq2\), the standard Somos-\(k\) sequence is defined by
\begin{equation}\label{eq:intro-somos}
 a_0=\cdots=a_{k-1}=1,\qquad
 a_na_{n-k}=\sum_{j=1}^{\lfloor k/2\rfloor}a_{n-j}a_{n-k+j}
 \quad(n\geq k).
\end{equation}
Somos discovered the order-six example in 1982 during his study of
addition formulas and presented its integrality problem in 1989
\cite{SomosHistory,SomosProblem}. Gale's accounts
\cite{Gale,GaleUpdate} described the early computations and the
related recurrences proposed by Raphael Robinson. Several independent
proofs of integrality for orders four and five were found in 1990;
Malouf published one in 1992 \cite{Malouf}. Propp's chronology
\cite{Propp} records Hickerson's proof for order six and Lotto's proof
for order seven, both obtained in April 1990.

Fomin and Zelevinsky placed these examples in their theory of the
Laurent phenomenon \cite{FZLaurent}. With independent initial
variables, the terms in the relevant recurrences are Laurent
polynomials over the coefficient ring. Their Theorems 1.4 and 1.8
apply respectively to the three-term and two-term right-hand sides of
the Gale--Robinson recurrences. Setting the initial variables equal to
one gives the integrality of Somos-4 through Somos-7. Subsequent
combinatorial formulas express terms of the octahedron and cube
recurrences through perfect matchings and groves
\cite{Speyer,CarrollSpeyer}. Explicit perfect-matching models for the
two-term right-hand-side Gale--Robinson recurrences were developed by
Bousquet-M\'elou, Propp, and West \cite{BMPW}.

\subsection{Higher orders}

The first noninteger in Somos-8 is
\[
 a_{17}=\frac{420514}{7}.
\]
The all-orders question is whether every standard Somos-\(k\) sequence
with \(k\geq8\) contains a noninteger. Stanley recorded this question
in his list of bijective proof problems \cite[p.~68]{Stanley}.
Somos's 2014 comment in OEIS A030127 also records the question of a
published proof for all orders \cite{OEIS030127}.

Let \(N(k)\) denote that position, with the indexing
in~\eqref{eq:intro-somos}. Theorem~\ref{thm:p8} proves that \(N(k)\)
exists for every \(k\geq8\), with
\[
 2k\leq N(k)\leq
 2k+\max\left\{1,
 \left\lfloor\frac{\lfloor k/2\rfloor-1}{4}\right\rfloor\right\}.
\]
For \(k=2,3\), every term is \(1\) by induction.
Together with the known results for orders four through seven, this gives the exact
classification: the standard sequence~\eqref{eq:intro-somos} is
integral precisely for \(2\leq k\leq7\).
Hanna's 2004 conjecture predicts the sharper location
\(N(k)\in\{2k,2k+1\}\) \cite{OEIS030127,OEIS101591}.

The proof for \(k\geq8192\) begins with an exact elimination of the
first two blocks of the recurrence. If a specified interval of terms
were integral, explicit quotients with cubic numerators would be
integers.
An integer difference operator annihilates sixteen terms of a
geometric expansion. The remaining values have absolute value less
than one and consequently vanish. Clearing denominators gives an
exponential polynomial with more real zeros than Rolle's theorem
permits. The finite interval \(8\leq k\leq8191\) is checked by exact
integer remainders in the original recurrence; the complete verifier
is included in Section~\ref{sec:p8}.

\subsection{Prime powers in Somos-4}

The divisibility properties of Somos-4 belong to the arithmetic of
elliptic divisibility sequences. Ward studied the repetition of
primes in these sequences \cite{WardMemoir,WardRepetition}.
Robinson established periodicity properties for Somos sequences and
recorded observations about the spacing of prime-power divisors
\cite{Robinson}. The elliptic interpretation of Somos-4 was developed
by Swart and Hone \cite{Swart,Hone}; Hone and Swart subsequently
studied stronger Laurent rings and arithmetic conditions for
integrality \cite{HoneSwart}. Uchida described valuations of general
Somos-4 sequences using canonical local heights \cite{Uchida}.

For the standard Somos-4 sequence, the curve and point are
\[
 E:\ y^2+y=x^3-x,\qquad P=(0,0).
\]
The denominator correspondence appears in
Everest--McLaren--Ward \cite[Examples 2.7--2.8]{EverestMcLarenWard};
Jones and Rouse give explicit coordinates for \([2n-3]P\)
in terms of neighboring Somos terms
\cite[proof of Corollary 1.2]{JonesRouse}.
Together with the classical local denominator-growth formula
\cite[Lemma 3.1]{EverestMcLarenWard}, these identities yield the
following consequence. Write \(v_p\) for the \(p\)-adic valuation
normalized by \(v_p(p)=1\). If an odd prime \(p\) divides \(a_n\), then
\[
 v_p\left(a_{\frac{(2n-3)p^j+3}{2}}\right)=v_p(a_n)+j
 \qquad(j\geq0).
\]
Theorem~\ref{thm:valuation} supplies a direct proof, including the
coordinate calculation and the convergence range of the formal
logarithm. It also gives the complete \(2\)-adic exception and the
absence of the bad prime \(37\). Corollary~\ref{cor:all-valuations}
describes all prime-power divisibility indices by the reduction
order of \(P\).

Van der Kamp proved arithmetic-progression results for
prime-power divisibility indices and reviewed Robinson's observations
\cite[Section 8]{Kamp}. The explicit formula above answers the
arbitrary-height question there for every occurring odd prime in the
standard Somos-4 sequence. Its proof uses the established elliptic
correspondence and local multiplication law.

\subsection{Three independent coefficients}

Gale's 1991 account extended Robinson's unit-coefficient observations
to recurrences with three coefficients \cite{Gale,SomosRefined}.
On 11 April 1999, Somos formulated a refined polynomial version of
the Gale--Robinson conjecture \cite{SomosRefined}. For integers
\(k,p,q,r\) with \(0<p<q<r\leq k/2\), set
\(a_0=\cdots=a_{k-1}=1\) and
\begin{equation}\label{eq:intro-three}
 a_na_{n-k}
  =x a_{n-p}a_{n-k+p}
   +y a_{n-q}a_{n-k+q}
   +z a_{n-r}a_{n-k+r}\qquad(n\geq k),
\end{equation}
where \(x,y,z\) are independent indeterminates. He conjectured that
every term belongs to \(\mathbb Z[x,y,z]\) if and only if
\[
 r=p+q\qquad\text{or}\qquad k=p+q+r.
\]
He also specified an interval for the first failure and two possible
divisors. The positive direction follows from
Fomin--Zelevinsky's Laurent theorem
\cite[Theorem 1.4]{FZLaurent}: the second equality is their
Gale--Robinson condition, and the first becomes that condition after
replacing the offset \(r\) by \(k-r\).
Hone, Kouloukas, and Ward identify these as the three-summand families
in the Laurent classification recalled in their treatment of
Hirota--Miwa reductions \cite[p.~6]{HKW}. The criterion here concerns
polynomiality in the coefficients when all initial terms equal one.

Theorem~\ref{p6:classification} proves the full three-coefficient
polynomial classification and its first-failure refinement.
Outside the two displayed families, the first nonpolynomial term
has index between \(2k\) and \(2k+p\), inclusive, and its reduced
denominator is
\[
 x+y+z\qquad\text{or}\qquad x(x+y+z)+y+z .
\]
These indices use the zero-based convention of this paper; Somos's
original initial block is indexed from one.

The necessary conditions are obtained directly in the coefficient
ring. The terms through index \(2k-1\) are polynomial, and the next
\(p+1\) terms have the two displayed candidate divisors. Restriction to the first
divisor reduces the numerator to a six-point polynomial identity.
Coefficient formulas for a two-delay recurrence settle most
parameters. Restriction to the second divisor, followed by first
variations and pole calculations, treats the remaining parameters.
All boundary cases and coefficient computations are included in
Section~\ref{sec:three-term}.

Throughout the paper, an empty sum is zero.

\section{Nonintegrality of the standard Somos sequences}\label{sec:p8}

For an integer $k\ge2$, let $(a_n)_{n\ge0}$ be defined by
\begin{equation}\label{eq:p8-def}
a_0=\cdots=a_{k-1}=1,
\qquad
 a_na_{n-k}=\sum_{j=1}^{\lfloor k/2\rfloor}a_{n-j}a_{n-k+j}
 \quad(n\ge k).
\end{equation}
Every term is a positive rational number, by induction. In particular, the
recurrence is defined for all $n\ge0$. Write $N(k)$ for the least index of a
noninteger term, when such an index exists.

\begin{theorem}\label{thm:p8}
For every integer $k\ge8$, the index $N(k)$ exists and satisfies
\[
 2k\le N(k)\le
 2k+\max\left\{1,
 \left\lfloor\frac{\lfloor k/2\rfloor-1}{4}\right\rfloor\right\}.
\]
\end{theorem}

We first prove the assertion for $k\ge8192$. Write
\[
 k=2m+\varepsilon,\qquad \varepsilon\in\{0,1\},\qquad
 A=m-1,\qquad \ell=m+\varepsilon,\qquad H=2^m,\qquad
 R=\left\lfloor\frac{m-1}{4}\right\rfloor.
\]
Thus $m\ge4096$ and $4R<m$.

\subsection{The first block}

Put $b_t=a_{k+t}$ and $c_t=b_t-1$ for $0\le t<k$. The divisors in
\eqref{eq:p8-def} are $1$ throughout this block, so $b_t,c_t$ are integers.
Expanding the products in \eqref{eq:p8-def} gives
\begin{equation}\label{eq:p8-c}
 c_t=A+\sum_{u=0}^{t-1}c_u+h_t,
\end{equation}
where $h_t=0$ for $t<\ell$ and
\begin{align}
 h_{m+s}&=c_s+\sum_{i=0}^s c_ic_{2s-i}
 &&(\varepsilon=0,\ 0\le s<m),\label{eq:p8-heven}\\
 h_{m+1+s}&=\sum_{i=0}^s c_ic_{2s+1-i}
 &&(\varepsilon=1,\ 0\le s<m).\label{eq:p8-hodd}
\end{align}
Indeed, the two linear ranges cover $0,\ldots,t-1$; for even $k$ the
central index $s$ occurs twice. The products have precisely the indices
in \eqref{eq:p8-heven} and \eqref{eq:p8-hodd}. Equation \eqref{eq:p8-c}
therefore gives
\begin{equation}\label{eq:p8-geometric}
 c_t=A2^t\quad(0\le t<\ell).
\end{equation}
Every product in \eqref{eq:p8-heven} or \eqref{eq:p8-hodd} has its first
index $i<\ell$, so its first factor is given by
\eqref{eq:p8-geometric}.

Set
\[
 Z=c_{k-1},\qquad
 W=\sum_{u=\ell}^{k-2}2^{k-2-u}c_u,\qquad
 F=\begin{cases} AH/2+A^2H^2/4,&\varepsilon=0,\\
                  A^2H^2/2,&\varepsilon=1.
   \end{cases}
\]
At the last index of \eqref{eq:p8-heven}, the terms $c_{m-1}$ and
$c_{m-1}^2$ give $F$. At the last index of \eqref{eq:p8-hodd}, the
product $c_{m-1}c_m$ gives $F$. Reindexing the other products by
$u=k-2-i$ gives $AW$ in both cases.
Thus
\begin{equation}\label{eq:p8-lastfirst}
 h_{k-1}=F+AW,\qquad
 \sum_{u=0}^{k-1}c_u=2Z-A-F-AW.
\end{equation}

We shall also need an upper bound for these two integers. Put
\[
 \mathcal B=2A(k+1),\qquad
 d_t=1+\left\lfloor\log_2\frac{k}{k-t}\right\rfloor
 \quad(0\le t<k),\qquad d=\lfloor\log_2k\rfloor+1.
\]
Then
\begin{equation}\label{eq:p8-firstheight}
 0<c_t\le 2^t\mathcal B^{d_t},\qquad
 Z\le2^{k-1}\mathcal B^d,\qquad
 W\le k2^{k-2}\mathcal B^d.
\end{equation}
Here is the induction proving the first inequality. Let
$f_t=c_t/2^t$ and $M_v=\max_{0\le u\le v}f_u$. Solving the prefix-sum
recurrence \eqref{eq:p8-c} gives
\[
 c_t=A2^t+h_t+\sum_{j=\ell}^{t-1}2^{t-1-j}h_j.
\]
For $j\ge\ell$ put $v=2j-k$. Each product in $h_j$ has the form
$A2^v f_{v-i}$, and there are at most $k$ such products. The extra
linear term in the even case is $A2^{j-m}$. It follows that
\begin{align*}
 f_t
 &\le A+Ak2^{-m}+Ak\sum_{j=\ell}^t2^{j-k}M_{2j-k}\\
 &\le A(k+1)+AkM_{2t-k}.
\end{align*}
The second inequality uses
$\sum_{j=\ell}^t2^{j-k}<2^{t-k+1}\le1$.
For $t<\ell$, $d_t=1$ and the desired bound follows from
\eqref{eq:p8-geometric}. For $t\ge\ell$,
$d_{2t-k}=d_t-1$, since $k-(2t-k)=2(k-t)$.
The numbers $d_t$ are nondecreasing. Induction therefore gives
$M_{2t-k}\le\mathcal B^{d_t-1}$, and
\[
 A(k+1)+Ak\mathcal B^{d_t-1}\le\mathcal B^{d_t}.
\]
This proves the first inequality in \eqref{eq:p8-firstheight}.
The other two follow by substituting the bound in the definitions of
$Z$ and $W$ and using $d_t\le d$.

\subsection{Elimination in the next block}

Let $D_r=a_{2k+r}$ for $0\le r\le R$. Splitting the sum in
\eqref{eq:p8-def} at $j=r$ gives
\begin{equation}\label{eq:p8-split}
 b_rD_r=\sum_{i=0}^{r-1}D_i b_{2r-i}+Q_r,\qquad
 Q_r=\sum_{u=2r+1}^{m+r}b_u b_{k+2r-u}.
\end{equation}
All indices in the last sum lie in the first block. In the first sum
$b_{2r-i}=1+A2^{2r-i}$, because $2r<\ell$.
Define $e_t=c_t-A2^t$. Expanding $Q_r$ gives
\begin{equation}\label{eq:p8-Q}
 Q_r=2(1+A4^r)Z+A(4^{r+1}-1)W+B_r,
\end{equation}
where
\begin{align}
 B_r={}&m-r-A2^{2r+1}-F
       +\mathbf1_{\varepsilon=0}c_{m+r}\notag\\
 &-A2^{2r+1}\sum_{v=\ell}^{\ell+r-1}2^{k-1-v}c_v
       +\sum_{u=\ell}^{m+r}e_uc_{k+2r-u}.
 \label{eq:p8-Bfinite}
\end{align}
Here $\mathbf1_{\varepsilon=0}$ equals $1$ for even $k$ and $0$ for
odd $k$.
To verify this formula, the constant terms contribute $m-r$.
The linear terms contribute
\[
 \sum_{u=2r+1}^{k-1}c_u+
 \mathbf1_{\varepsilon=0}c_{m+r}
 =2Z-A2^{2r+1}-F-AW+
 \mathbf1_{\varepsilon=0}c_{m+r},
\]
by \eqref{eq:p8-lastfirst}. In the quadratic terms use
$c_u=A2^u+e_u$ and then $v=k+2r-u$. Their geometric part is
\[
 A2^{2r+1}\left(
 2W+Z-\sum_{v=\ell}^{\ell+r-1}2^{k-1-v}c_v\right),
\]
and their remaining part is the last sum in \eqref{eq:p8-Bfinite}.
Adding these three expressions proves \eqref{eq:p8-Q}.

The dependence on $Z,W$ can now be removed. Let $E$ denote the shift
$r\mapsto r+1$ and set $L=(E-1)(E-4)$. If
$U_r=b_rD_r-Q_r$, then \eqref{eq:p8-split} implies
\[
 U_r=\sum_{0\le i<r}D_i+A4^r\sum_{0\le i<r}2^{-i}D_i.
\]
Taking the two differences in $L$ gives
\[
 LU_r=b_{r+3}D_{r+1}-(b_{r+2}+3)D_r.
\]
Both coefficients of $Z,W$ in \eqref{eq:p8-Q} are combinations of
$1$ and $4^r$, and hence $LQ_r=LB_r$. Substitution gives
\[
 b_{r+2}D_{r+2}-6(1+3A2^r)D_{r+1}+8b_rD_r=LB_r.
\]
Equivalently, for $1\le r\le R-1$,
\begin{equation}\label{eq:p8-second}
 b_{r+1}(D_{r+1}-4D_r)
 -2b_{r-1}(D_r-4D_{r-1})
 =B_{r+1}-5B_r+4B_{r-1}.
\end{equation}
Only $B_0,\ldots,B_R$ occur in this equation.

\subsection{The forcing polynomials}

The formulas for $B_r$ needed below involve only initial segments of
the deviations $e_t$. For integers $s\ge0$ with $2s<m$,
\begin{align}
 e_{m+s}
 &=\frac{A^2}{2}(3s+1)4^s+
   \left(\frac A2s+\frac{A(A+2)}2\right)2^s
 &&(\varepsilon=0),\label{eq:p8-even-deviation}\\
 e_{m+1+s}
 &=A^2\bigl((3s+1)4^s+2^s\bigr)
 &&(\varepsilon=1).\label{eq:p8-odd-deviation}
\end{align}
Indeed, the factors in $h_{\ell+i}$ are geometric in this range, so
\[
 h_{m+i}=A2^i+A^2(i+1)4^i,\qquad
 h_{m+1+i}=2A^2(i+1)4^i.
\]
Also
\[
 e_{\ell+s}=h_{\ell+s}+\sum_{i=0}^{s-1}2^{s-1-i}h_{\ell+i}.
\]
The sums $\sum_{i=0}^{s-1}2^i=2^s-1$ and
$\sum_{i=0}^{s-1}(i+1)2^i=(s-1)2^s+1$ give
\eqref{eq:p8-even-deviation} and \eqref{eq:p8-odd-deviation}.
Since $4r<m$, these identities apply to every deviation in
\eqref{eq:p8-Bfinite}.

In the odd case, substitution in \eqref{eq:p8-Bfinite} yields
\begin{align}
 B_r={}&m-r-\frac{A^2H^2}{2}\notag\\
 &+\left(-2A-2A^2rH^2+\frac{A^4(r+5)}2\right)4^r\notag\\
 &+\frac{A^4(6r^3-3r^2+13r-10)}4\,16^r.
 \label{eq:p8-Bodd}
\end{align}
For the even case put $U=A^2/2$, $V=A/2$, $C=A(A+2)/2$, and define
\begin{align*}
 H_{16}(r)&=\frac{U^2(r+1)(12r^2+9r+2)}2
             +2U\{V(6r-8)+C(6r-2)\},\\
 H_4(r)&=U\{V(10r+16)+5C\}
       +\frac{V^2r(r+1)(4r-1)}6
       +(r+1)(2rVC+C^2).
\end{align*}
Then
\begin{align}
 B_r={}&m-r-F+(AH+Vr+C)2^r\notag\\
 &+\{-2A-A^2rH^2+U(3r+1)+AH(Vr+C)+H_4(r)\}4^r\notag\\
 &+U(3r+1)(AH+Vr+C)8^r+H_{16}(r)16^r.
 \label{eq:p8-Beven}
\end{align}
Here are the convolution identities establishing these substitutions.
For the even case let $E_s=U(3s+1)4^s+(Vs+C)2^s$. Then
\begin{equation}\label{eq:p8-conveven}
 \sum_{s=0}^r E_sE_{2r-s}
 =H_{16}(r)16^r+U(3r+1)(Vr+C)8^r+H_4(r)4^r.
\end{equation}
For the odd case let $E_s=A^2((3s+1)4^s+2^s)$. Then
\begin{equation}\label{eq:p8-convodd}
 \sum_{s=0}^{r-1}E_sE_{2r-1-s}
 =A^4\left\{
 \frac{6r^3-3r^2+13r-10}{4}16^r+\frac{r+5}{2}4^r\right\}.
\end{equation}
To prove \eqref{eq:p8-conveven}, use
\[
 \sum_{s\ge0}E_sz^s
 =\frac{U(1+8z)}{(1-4z)^2}
  +\frac{C+2(V-C)z}{(1-2z)^2}.
\]
The coefficient at $z^n$ in its square is
$L_4(n)4^n+L_2(n)2^n$, where
\begin{align*}
 L_4(n)&=U^2\left(\frac32n^3+3n^2+\frac52n+1\right)
          +4U\{3n(C+V)-2C-8V\},\\
 L_2(n)&=\frac{V^2(n^3-n)}6+CVn^2
          +(C^2+CV+10UV)n+C^2+10CU+32UV.
\end{align*}
To check this coefficient formula, substitute the four identities
\begin{align*}
 \sum_{n\ge0}w^n&=\frac1{1-w},&
 \sum_{n\ge0}nw^n&=\frac{w}{(1-w)^2},\\
 \sum_{n\ge0}n^2w^n&=\frac{w(1+w)}{(1-w)^3},&
 \sum_{n\ge0}n^3w^n&=\frac{w(1+4w+w^2)}{(1-w)^4}
\end{align*}
in $\sum_{n\ge0}\{L_4(n)(4z)^n+L_2(n)(2z)^n\}$.
The resulting rational function is the square just displayed.
The last three identities follow by repeated application of
$w\,d/dw$ to the first one.
The full-convolution coefficient at $2r$, plus $E_r^2$, is twice the
left side of \eqref{eq:p8-conveven}; substitution gives $H_{16}$ and
$H_4$. For the odd case use the same coefficient formula with
$U=C=A^2$ and $V=0$. Its coefficient at $2r-1$ is twice the left
side of \eqref{eq:p8-convodd}, which gives the stated expression.
For $r=0$, the right side of \eqref{eq:p8-convodd} is zero.

The two boundary sums in \eqref{eq:p8-Bfinite} are
\begin{align*}
 A2^{2r+1}\sum_{v=\ell}^{\ell+r-1}2^{k-1-v}c_v
 &=2^\varepsilon A^2H^2r4^r
    +AH4^r\sum_{s=0}^{r-1}2^{-s}E_s,\\
 \sum_{u=\ell}^{m+r}e_uc_{k+2r-u}
 &=AH4^r\sum_{s=0}^{r-\varepsilon}2^{-s}E_s
    +\sum_{s=0}^{r-\varepsilon}E_sE_{2r-\varepsilon-s}.
\end{align*}
Here $E_s=e_{\ell+s}$ is the corresponding sequence above. The first
identity follows from $v=\ell+s$ and
$c_{\ell+s}=2^\varepsilon AH2^s+E_s$; the second follows from
$u=\ell+s$ and $c_{k+2r-u}=AH4^r2^{-s}+E_{2r-\varepsilon-s}$.
The sums involving $2^{-s}E_s$ cancel, except for the last term when
$\varepsilon=0$. Thus the even expression before expanding its
convolution is
\[
 m-r-F-2A4^r-A^2H^2r4^r+AH2^r+E_r+AH2^rE_r
 +\sum_{s=0}^rE_sE_{2r-s}.
\]
The odd expression is
\[
 m-r-2A4^r-A^2H^2/2-2A^2H^2r4^r
 +\sum_{s=0}^{r-1}E_sE_{2r-1-s}.
\]
Equations \eqref{eq:p8-conveven} and \eqref{eq:p8-convodd} now give
\eqref{eq:p8-Beven} and \eqref{eq:p8-Bodd} term by term.

\subsection{An integer quotient with a cubic numerator}

For $1\le r\le R$ define
\[
 K_r=\frac{b_{r-1}b_r(D_r-4D_{r-1})}{2^{r+1}}.
\]
Multiplying \eqref{eq:p8-second} by $b_r/2^{r+2}$ gives
\begin{equation}\label{eq:p8-Kdifference}
 K_{r+1}-K_r
 =\frac{b_r(B_{r+1}-5B_r+4B_{r-1})}{2^{r+2}}.
\end{equation}
Let $B(r,t)$ denote \eqref{eq:p8-Bodd} or \eqref{eq:p8-Beven} with
$2^{jr}$ replaced by $t^j$. We shall use the Laurent polynomial
\[
 \mathcal P(r,t)=\sum_{j=-1}^4p_j(r)t^j.
\]
In the odd case its coefficients are
\begin{align}
 p_{-1}&=-\frac32,\notag\\
 p_0&=\frac{3Ar}{4},\notag\\
 p_1&=\frac{3A^2(A^2-4H^2)}8,\notag\\
 p_2&=\frac{A^3(A^2-4H^2)}8,\notag\\
 p_3&=\frac{3A^4(30870r^3+8379r^2+32445r-18824)}{153664},\notag\\
 p_4&=\frac{A^5(18r^3+9r^2+15r-8)}{64}.
 \label{eq:p8-Podd}
\end{align}
In the even case they are
\begin{align}
 p_{-1}&=-\frac32,\notag\\
 p_0&=-\frac{Ar(2A+4H+r-9)}{16},\notag\\
 p_1&=\frac{A^2}{16}
 (3A^2+12Ar+32A-12H^2+2H+6r^2+11r+28),\notag\\
 p_2&=\frac{A^3}{288}
 \bigl(18A^2+135Ar+324A-72H^2+126Hr\notag\\
 &\hspace{24mm}+180H+99r^2+375r+274\bigr),\notag\\
 p_3&=\frac{A^3}{307328}
 \bigl(28812A^2r+38416A^2+57624AHr+76832AH\notag\\
 &\hspace{29mm}+185220Ar^3+495831Ar^2+672763Ar\notag\\
 &\hspace{29mm}+77232A+1111320r-455112\bigr),\notag\\
 p_4&=\frac{A^4}{128}
 (36Ar^3+99Ar^2+111Ar+8A+216r-72).
 \label{eq:p8-Peven}
\end{align}
These coefficients satisfy
\begin{equation}\label{eq:p8-antidifference}
 \mathcal P(r+1,2t)-\mathcal P(r,t)
 =\frac{1+At}{4t}
 \bigl(B(r+1,2t)-5B(r,t)+4B(r-1,t/2)\bigr).
\end{equation}
To verify this identity, write
$B(r,t)=\sum_{j=0}^4\beta_j(r)t^j$, with all other $\beta_j=0$, and set
\[
 g_j(r)=2^j\beta_j(r+1)-5\beta_j(r)
                  +2^{2-j}\beta_j(r-1),\qquad
 q_j(r)=\frac{g_{j+1}(r)+Ag_j(r)}4.
\]
The coefficient at $t^j$ in \eqref{eq:p8-antidifference} is the equality
\begin{equation}\label{eq:p8-coefficientcheck}
 2^jp_j(r+1)-p_j(r)=q_j(r).
\end{equation}
For $j\ne0$, let $\Delta q(r)=q(r+1)-q(r)$. Each $q_j$ has degree at
most $3$, and the finite formula
\[
 p_j(r)=\sum_{h=0}^3
 \frac{(-2^j)^h}{(2^j-1)^{h+1}}\Delta^hq_j(r)
\]
solves \eqref{eq:p8-coefficientcheck}: multiplication by
$(2^j-1)+2^j\Delta$ cancels consecutive terms, and $\Delta^4q_j=0$.
For $j=0$, the listed $p_0$ has zero constant term and
$p_0(r+1)-p_0(r)=q_0(r)$, where
\[
 q_0(r)=\begin{cases}
 3A/4,&\varepsilon=1,\\
 -A(2A+4H+2r-8)/16,&\varepsilon=0.
 \end{cases}
\]
Substituting the coefficients in \eqref{eq:p8-Bodd} and
\eqref{eq:p8-Beven} in this finite formula gives
\eqref{eq:p8-Podd} and \eqref{eq:p8-Peven}. This establishes
\eqref{eq:p8-antidifference} as an identity in
$\mathbb Q[A,H,r,t,t^{-1}]$.

By \eqref{eq:p8-Kdifference} and \eqref{eq:p8-antidifference},
\begin{equation}\label{eq:p8-KP}
 K_r=J+\mathcal P(r,2^r),\qquad
 J=K_1-\mathcal P(1,2)
 \quad(1\le r\le R).
\end{equation}
Use the common integer
\[
 M=2765952=2^7\cdot3^2\cdot7^4.
\]
It is divisible by $4$ and clears all denominators in both coefficient
lists. In addition, for every $j>0$ the polynomial $Mp_j/A^j$ has
integer coefficients, as the displayed lists show. Define
\begin{equation}\label{eq:p8-Pi}
 \Pi(r)=M\{J+\mathcal P(r,-1/A)\}=\widetilde J+f(r),\qquad
 f(0)=0.
\end{equation}
Explicitly,
\begin{align}
 f(r)&=-144A(6174r^3+441r^2-6741r)
 &&(\varepsilon=1),\label{eq:p8-fodd}\\
 f(r)&=-16\{55566Ar^3+161406Ar^2
                +(86436A^2+25032A+333396)r\}
 &&(\varepsilon=0).\label{eq:p8-feven}
\end{align}
Thus the cubic coefficient of $\Pi$ is $-889056A$ in both cases.
In particular, $\Pi$ is nonzero.

Suppose now that $D_0,\ldots,D_R$ are integers. Then $MK_1$ and
$M\mathcal P(1,2)$ are integers, so $MJ\in\mathbb Z$.
For $r\ge1$, $b_r=1+A2^r$ is odd, and
$K_r\in b_r\mathbb Z[1/2]$, where
$\mathbb Z[1/2]=\{z/2^v:z\in\mathbb Z,\ v\in\mathbb Z_{\ge0}\}$.
The coefficient conditions above give
\[
 M\{\mathcal P(r,2^r)-\mathcal P(r,-1/A)\}
 \in b_r\mathbb Z[1/2].
\]
Indeed, the difference for a positive power $t^j$ is an integer
polynomial multiple of $(At)^j-(-1)^j$, which is divisible by $1+At$;
the difference for $t^{-1}$ is
$t^{-1}+A=(1+At)/t$. The constant term makes no contribution.
The same coefficient conditions show that $M\mathcal P(r,-1/A)$ is
an integer. Equation \eqref{eq:p8-KP} therefore implies
$\Pi(r)\in b_r\mathbb Z[1/2]\cap\mathbb Z=b_r\mathbb Z$, since $b_r$
is odd. Consequently
\begin{equation}\label{eq:p8-integralquotients}
 \frac{\Pi(r)}{1+A2^r}\in\mathbb Z
 \quad(1\le r\le R).
\end{equation}

We record a bound on $\Pi$ which is independent of the integrality
assumption. At $r=0,1$, \eqref{eq:p8-split} gives
$b_0D_0=Q_0$ and $b_1D_1=D_0b_2+Q_1$. Hence
\begin{align*}
 K_1
 &=\frac{(A+1)Q_1-(4A+3)Q_0}{4}\\
 &=-(A+1)Z+\frac{3A(A+2)}4W
     +\frac{(A+1)B_1-(4A+3)B_0}{4}.
\end{align*}
Inserting this expression in \eqref{eq:p8-Pi} gives
\begin{equation}\label{eq:p8-Jtilde}
 \widetilde J=-M(A+1)Z+\frac{3MA(A+2)}4W+S(A,H).
\end{equation}
For odd $k$ the polynomial $S$ is
\begin{align}
 S=18\bigl(&-1152A^4+57624A^3H^2-38416A^3
 +192080A^2H^2\notag\\
 &-115248A^2+153664AH^2-154816A\bigr).
 \label{eq:p8-Sodd}
\end{align}
For even $k$ it is
\begin{align}
 S={}&-3600A^4+518616A^3H^2-264208A^3
       +1728720A^2H^2\notag\\
 &+1037232A^2H-6914880A^2+1382976AH^2
       +1382976AH-5497088A+2540160.
 \label{eq:p8-Seven}
\end{align}
Both identities follow by substituting the displayed polynomials in
\[
 S=M\left\{
 \frac{(A+1)B(1,2)-(4A+3)B(0,1)}4
       -\mathcal P(1,2)+\mathcal P(0,-1/A)\right\},
\]
and using $m=A+1$. Equations \eqref{eq:p8-fodd}--\eqref{eq:p8-Seven}
also give $\Pi\in\mathbb Z[r]$ directly.

The sums of the absolute coefficients of $S$ are $12834000$ and
$21270456$, both less than $2^{25}$. Those of $f$ are $1923264$ and
$10589376$, both less than $2^{24}$. Every monomial of $S$ has absolute
value at most $(k+1)^4H^2$; for $0\le r\le R$, every monomial of $f$
has absolute value at most $(k+1)^4$.
Using $M<2^{22}$, $H^2\le2^k$ and
\eqref{eq:p8-firstheight} in \eqref{eq:p8-Jtilde} now gives
\begin{align*}
 M(A+1)Z+\frac{3MA(A+2)}4W
 &<2^{k+23}(k+1)^3\mathcal B^d,\\
 |S|&<2^{k+25}(k+1)^4\mathcal B^d,\\
 \max_{0\le r\le R}|\Pi(r)|
 &<2^{k+27}(k+1)^4\mathcal B^d.
\end{align*}
Here and below the maxima range over integers $r$.
Let $s=\log_2(k+1)$. For $m\ge4096$,
\[
 s\le\log_2(2m+2)\le\frac{\sqrt m}{4}.
\]
The last inequality holds at $m=4096$, and its difference has positive
derivative thereafter, since
$(m+1)\log2>8\sqrt m$. Since $\mathcal B\le(k+1)^2$ and $d\le s+1$,
\begin{align*}
 \log_2\max_{0\le r\le R}|\Pi(r)|
 &<k+27+4s+2s(s+1)\\
 &\le2m+28+\frac m8+\frac32\sqrt m
 <\frac{5m}{2}.
\end{align*}
For the last step, $28\le m/128$ and
$(3/2)\sqrt m\le3m/128$ for $m\ge4096$.
We have proved
\begin{equation}\label{eq:p8-Piheight}
 \max_{0\le r\le R}|\Pi(r)|<2^{5m/2}.
\end{equation}

\subsection{An obstruction to integral exponential quotients}

\begin{lemma}\label{lem:p8-quotients}
Let $m\ge4096$ be an integer, let $R=\lfloor(m-1)/4\rfloor$, and let
$A\ge1$ be real. Let $P$ be a nonzero real polynomial of degree at most
$3$ such that $|P(r)|\le2^{5m/2}$ for every integer $0\le r<R$.
Then the numbers $P(r)/(1+A2^r)$, $1\le r<R$, are not all integers.
\end{lemma}

\begin{proof}
Let $E$ be the shift operator and write
\[
 T=\prod_{h=1}^{16}(2^hE-1)^4
   =\sum_{j=0}^{64}t_jE^j\in\mathbb Z[E].
\]
Its constant coefficient is $t_0=1$, and
\begin{equation}\label{eq:p8-Tnorm}
 \sum_{j=0}^{64}|t_j|
 \le\prod_{h=1}^{16}(2^h+1)^4<2^{550}.
\end{equation}
Indeed, the logarithm to base $2$ of this product is
\[
 4\sum_{h=1}^{16}h+
 4\sum_{h=1}^{16}\log_2(1+2^{-h})
 <544+\frac4{\log2}<550.
\]
If $Q$ has degree at most $3$, then
$(2^hE-1)^4(Q(r)2^{-hr})=0$: each application replaces $Q$ by its
forward difference. All factors of $T$ commute.

Put $u_r=P(r)/(1+A2^r)$. The finite geometric identity
\[
 \frac1{1+X}=\sum_{h=1}^{16}(-1)^{h-1}X^{-h}
                   +\frac{X^{-16}}{1+X}
 \quad(X>0)
\]
gives
\[
 u_r=\sum_{h=1}^{16}(-1)^{h-1}A^{-h}P(r)2^{-hr}+\rho_r,
 \qquad |\rho_r|\le |P(r)|2^{-17r}.
\]
The operator $T$ kills the finite sum. Take $r_0=R-324$. For each of
$r_0,r_0+1,\ldots,r_0+259$, every index used by $T$ lies between $1$
and $R-1$, because $r_0\ge699$ and
$r_0+259+64=R-1$. By \eqref{eq:p8-Tnorm},
\[
 |Tu_r|<2^{550+5m/2-17r_0}
 \le2^{6075-7m/4}<1.
\]
The middle inequality uses $R\ge m/4-1$, and the last uses $m\ge4096$.
If all $u_r$ in the stated interval were integers, $Tu_r$ would therefore
vanish at these $260$ distinct points.

Define the ordinary polynomial in independent variables $r,x$
\[
 G(r,x)=\sum_{j=0}^{64}t_jP(r+j)
          \prod_{\substack{0\le h\le64\\h\ne j}}(1+A2^hx).
\]
It has degree at most $64$ in $x$ and at most $3$ in $r$, and
\[
 G(r,2^r)=\left(\prod_{h=0}^{64}(1+A2^{r+h})\right)Tu_r.
\]
It is nonzero, since
\[
 G(r,-1/A)=P(r)\prod_{h=1}^{64}(1-2^h)\ne0
\]
as a polynomial. Writing $G(r,x)=\sum_{j=0}^{64}g_j(r)x^j$, its
substitution $G(r,2^r)$ is also nonzero: after division by the largest
occurring exponential, the corresponding nonzero polynomial dominates
all terms with smaller exponents as $r\to+\infty$.

Consider a function
\[
 f(x)=\sum_{j=1}^s q_j(x)e^{\lambda_jx},\qquad
 \lambda_1<\cdots<\lambda_s,\qquad d_j=\deg q_j,
\]
where each $q_j$ is a nonzero real polynomial.
It has at most $\sum_j(d_j+1)-1$ distinct real zeros.
This follows by induction on $s$. For $s=1$, divide by the nonvanishing
exponential and use the polynomial root bound. For $s>1$, divide by
$e^{\lambda_1x}$ and differentiate $d_1+1$ times. The first summand
vanishes. Each other summand retains a nonzero polynomial of the same
degree, since the map $q\mapsto q'+(\lambda_j-\lambda_1)q$ is invertible
on polynomials of bounded degree. Repeated Rolle's theorem shows that any
finite set of $N$ zeros produces at least $N-d_1-1$ zeros of the
resulting function. The induction hypothesis bounds that number and
gives the assertion.

Apply this bound to
$G(r,2^r)=\sum_{j=0}^{64}g_j(r)e^{j(\log2)r}$, omitting zero
coefficients. There are at most $65$ exponents and each polynomial
has degree at most $3$. Thus it has at most $259$ real zeros, contrary
to the $260$ zeros already obtained.
\end{proof}

If $D_0,\ldots,D_R$ were all integers, equations
\eqref{eq:p8-integralquotients} and \eqref{eq:p8-Piheight} would
contradict Lemma~\ref{lem:p8-quotients}, because $\Pi$ is a nonzero
cubic. Hence $N(k)\le2k+R$ for $k\ge8192$.

\subsection{The finite interval}

For $8\le k\le8191$, the following exact finite computation gives
$N(k)\in\{2k,2k+1\}$. In this subsection put $m=\lfloor k/2\rfloor$.
The first block can be computed modulo any
positive integer $q$, since all its divisors are $1$.
The divisor at index $2k$ is $a_k=m$; compute its numerator modulo
$m$. A nonzero remainder proves $N(k)=2k$.
If the remainder is zero, $a_{2k}$ is an integer. The next divisor is
$a_{k+1}=2m-1$. Modulo $2m-1$, the inverse of $m$ is $2$, so the
residue of $a_{2k}$ is twice the residue of its numerator.
Substituting this residue in the original sum computes the next
remainder exactly. Its nonvanishing proves $N(k)=2k+1$.

Here is a complete C++17 verifier. The integers in its products are
residues less than $8191$, and each sum has at most $4095$ terms.
Every sum is therefore less than
$4095\cdot8190^2<2^{39}$, within the range of \texttt{uint64\_t}.
The output is \texttt{8184 49 0}: $8184$ checked orders, $49$ with
first failure at $2k+1$, and zero orders passing both tests.
\begin{verbatim}
#include <cstdint>
#include <iostream>
#include <vector>
using U = std::uint64_t;
U numerator(const std::vector<U>& a, int n, int k) {
    U v = 0;
    for (int j = 1; j <= k/2; ++j)
        v += a[n-j] * a[n-k+j];
    return v;
}
std::vector<U> block(int k, U q) {
    std::vector<U> a(2*k+2, 1);
    for (int n = k; n < 2*k; ++n)
        a[n] = numerator(a,n,k) % q;
    return a;
}
int main() {
    int checked = 0, delayed = 0, escaped = 0;
    for (int k = 8; k <= 8191; ++k) {
        U m = k/2;
        auto a = block(k,m);
        U r = numerator(a,2*k,k) % m;
        if (r == 0) {
            U q = 2*m-1;
            a = block(k,q);
            a[2*k] = 2*(numerator(a,2*k,k) % q) % q;
            r = numerator(a,2*k+1,k) % q;
            if (r != 0) ++delayed;
            else ++escaped;
        }
        ++checked;
    }
    std::cout << checked << ' ' << delayed << ' '
              << escaped << '\n';
    return escaped != 0;
}
\end{verbatim}

For every $k$, the terms preceding $a_{2k}$ are integers, since the
only divisors used there are initial entries equal to $1$.
The finite verification and the estimate for $k\ge8192$ prove both
bounds in Theorem~\ref{thm:p8}.

\clearpage
\section{Prime powers in Somos-4}\label{sec:valuations}

In this section,
\[
 a_0=a_1=a_2=a_3=1,\qquad
 a_{n+4}a_n=a_{n+3}a_{n+1}+a_{n+2}^2\qquad(n\geq0).
\]
For a prime \(p\), \(v_p\) denotes the valuation normalized by \(v_p(p)=1\).

\begin{theorem}\label{thm:valuation}
If \(p\) is an odd prime and \(p\mid a_n\), then, for every integer \(j\geq0\),
\[
 n_j=\frac{(2n-3)p^j+3}{2},\qquad
 v_p(a_{n_j})=v_p(a_n)+j.
\]
Moreover,
\[
 v_2(a_n)=
 \begin{cases}1,&n\equiv4\pmod5,\\0,&n\not\equiv4\pmod5,\end{cases}
 \qquad 37\nmid a_n .
\]
\end{theorem}

We give the coordinate and local calculations explicitly. The elliptic
curve correspondence is due to the earlier work discussed in the
introduction; the coordinates below are those in
\cite[proof of Corollary 1.2]{JonesRouse}.

\subsection{The elliptic curve and its denominators}

Set
\[
 F(a,b,c,d)=a^2d^2-4abcd+ac^3+b^3d+b^2c^2.
\]
With \(e=(bd+c^2)/a\), expansion gives
\begin{equation}\label{eq:quartic-invariant}
 F(b,c,d,e)=\frac ea F(a,b,c,d).
\end{equation}
The recurrence first defines positive rational numbers. Since
\(F(1,1,1,1)=0\), equation~\eqref{eq:quartic-invariant} proves that
\(F\) vanishes on every consecutive quadruple.

We now prove simultaneously that all terms are integers and that the
terms in every consecutive quadruple are pairwise coprime. Suppose this
holds for \(a,b,c,d\). Reduction of \(F=0\) modulo \(a\) gives
\(b^2(bd+c^2)\equiv0\pmod a\). Since \(\gcd(a,b)=1\), the next term
\(e=(bd+c^2)/a\) is an integer. A prime dividing \(e\) and \(b\), or \(e\)
and \(d\), would divide \(c\). A prime dividing \(e\) and \(c\) would
divide \(bd\). Each possibility contradicts pairwise coprimality of
\(a,b,c,d\). Thus \(b,c,d,e\) are pairwise coprime, completing the
induction.

Consider
\[
 E:\ y^2+y=x^3-x,\qquad P=(0,0).
\]
A bar denotes reduction modulo the prime under consideration.
The identity of the group law is denoted by \(O\), and \([m]P\) denotes
the integer multiple of \(P\). The equation has discriminant \(37\),
and \(2P=(1,0)\). It is minimal at every prime: discriminant
valuations of isomorphic integral Weierstrass equations differ by a
multiple of \(12\), whereas the present valuations are at most \(1\).
For \(n\geq1\), define
\begin{equation}\label{eq:somos-elliptic}
 X_n=\frac{a_n^2-a_{n-1}a_{n+1}}{a_n^2},\qquad
 Y_n=\frac{a_{n-1}^2a_{n+2}-2a_{n-1}a_na_{n+1}}{a_n^3}.
\end{equation}
We claim that
\begin{equation}\label{eq:odd-orbit}
 (X_n,Y_n)=[2n-3]P.
\end{equation}
For its verification, write
\[
 X=\frac{b^2-ac}{b^2},\qquad
 Y=\frac{a^2d-2abc}{b^3},
 \qquad (a,b,c,d)=(a_{n-1},a_n,a_{n+1},a_{n+2}).
\]
Then
\[
 Y^2+Y-X^3+X=\frac{a^2}{b^6}F(a,b,c,d)=0.
\]
Positivity gives \(X\neq1\). The line through \((X,Y)\) and \((1,0)\)
has slope \(\lambda=(2bc-ad)/(bc)\). Hence their sum has coordinates
\[
 X_+=\lambda^2-X-1,\qquad
 Y_+=-Y-1+\lambda(X-X_+).
\]
Let \(X',Y'\) be the expressions for \(X,Y\) with
\((a,b,c,d)\) replaced by \((b,c,d,e)\). The two required identities are
\[
 X_+-X'=\frac{F(a,b,c,d)}{b^2c^2},\qquad
 Y_+-Y'=\frac{a^2d-2abc-b^3}{ab^3c^3}F(a,b,c,d).
\]
They prove that \((X_{n+1},Y_{n+1})=(X_n,Y_n)+2P\).
Since \((X_1,Y_1)=(0,-1)=-P\), equation~\eqref{eq:odd-orbit} follows.

If a rational point has \(v_p(x)<0\), its equation forces
\(v_p(y)<0\) and \(2v_p(y)=3v_p(x)\): on each side the term of
lowest valuation is unique. Thus every negative valuation of \(x\)
is even. For every multiple \([m]P\neq O\), write its reduced
\(x\)-coordinate as
\[
 x([m]P)=\frac{A_m}{B_m^2},\qquad
 A_m\in\mathbb Z,\quad B_m>0,\quad \gcd(A_m,B_m)=1.
\]
Negation sends \((x,y)\) to \((x,-y-1)\), so \(B_{-m}=B_m\).
Pairwise coprimality yields
\[
 \gcd(a_n^2-a_{n-1}a_{n+1},a_n)=1.
\]
Consequently,
\begin{equation}\label{eq:denominator-correspondence}
 B_{|2n-3|}=a_n\qquad(n\geq0).
\end{equation}
At \(n=0\) this says \(B_3=1\), as follows from \(3P=(-1,-1)\).
The construction already shows that each odd multiple appearing here
is finite. The next calculation also shows that \(P\) has infinite order.

\subsection{A local valuation calculation}

We recall the formal group of an integral Weierstrass equation at
\(O\); see \cite[Chapter IV]{Silverman}. Put \(t=-x/y\) and \(w=-1/y\).
For the present equation,
\[
 w=t^3+(1-t)w^2.
\]
Successive comparison of coefficients gives
\(w=t^3U(t)\), with \(U(t)\in1+t\mathbb Z[[t]]\).
The chord-and-tangent law at \(O\) therefore defines a one-dimensional
commutative formal group
\[
 \mathcal F(T_1,T_2)\in\mathbb Z[[T_1,T_2]],\qquad
 \mathcal F(T_1,T_2)=T_1+T_2+\text{terms of total degree at least }2.
\]
For any prime \(p\), the points reducing to \(O\) form the group
parametrized by \(t\in p\mathbb Z_p\), with \(t=0\) corresponding to
\(O\). For \(t\neq0\),
\begin{equation}\label{eq:parameter-denominator}
 x=t^{-2}U(t)^{-1},\qquad y=-t^{-3}U(t)^{-1}.
\end{equation}
Here \(U(t)\) is a unit. Conversely, \(v_p(x(R))<0\) gives
\(v_p(y(R))=3v_p(x(R))/2\), so the projective point
\((x(R):y(R):1)\) reduces to \((0:1:0)=O\).
Thus, if \(x(R)=A/B^2\) is reduced, then \(p\mid B\) exactly when
\(R\) reduces to \(O\), and in this case
\(v_p(t(R))=v_p(B)\). This construction uses the smooth point \(O\)
also when \(p=37\).

Let \(R\) be a nonzero point in this formal neighborhood and put
\(e=v_p(t(R))\geq1\). For an integer \(u\) prime to \(p\), the integral
multiplication series
\[
 [u]_{\mathcal F}(T)=uT+O(T^2)
\]
shows that \(v_p(t([u]R))=e\).

For odd \(p\), the precise formula for every nonzero integer \(u\) is
\begin{equation}\label{eq:formal-lifting}
 v_p(t([u]R))=e+v_p(u).
\end{equation}
Here is the convergence and valuation argument. The invariant
differential of the formal group has the form
\[
 \omega(T)=(1+c_1T+c_2T^2+\cdots)\,dT,\qquad c_i\in\mathbb Z_p.
\]
Its integral
\[
 \log_{\mathcal F}(T)=T+
     \sum_{\nu\geq2}\frac{c_{\nu-1}}{\nu}T^\nu
\]
satisfies
\(\log_{\mathcal F}(\mathcal F(T_1,T_2))
 =\log_{\mathcal F}(T_1)+\log_{\mathcal F}(T_2)\).
For \(e\geq1\), odd \(p\), and \(\nu\geq2\),
\[
 \nu e-v_p(\nu)\geq e+1.
\]
Indeed \(v_p(2)=0\); for \(\nu\geq3\), the inequality
\(v_p(\nu)\leq \nu-2\) follows from \(p\geq3\).
The estimates tend to infinity with \(\nu\), so the series converges
and preserves the valuation of every nonzero element of \(p\mathbb Z_p\).
Moreover,
\[
 \log_{\mathcal F}([u]_{\mathcal F}(t))
   =u\log_{\mathcal F}(t).
\]
For \(u\neq0\) and \(t\neq0\), the right-hand side is nonzero.
Consequently \([u]_{\mathcal F}(t)\neq0\), and taking valuations proves
\eqref{eq:formal-lifting}. This also proves that the formal
neighborhood has no nonzero torsion for odd \(p\).

Equation~\eqref{eq:somos-elliptic} gives
\(7P=(-5/9,8/27)\), whose parameter \(15/8\) has positive
\(3\)-adic valuation. Hence \(7P\), and therefore \(P\), has infinite
order. Combining~\eqref{eq:parameter-denominator}
and~\eqref{eq:formal-lifting} gives
\begin{equation}\label{eq:elliptic-valuation}
 v_p(B_{mu})=v_p(B_m)+v_p(u)
 \quad\text{if \(p\) is odd and \(p\mid B_m\)}.
\end{equation}
This is the elliptic-denominator multiplication law
\cite[Lemma 3.1]{EverestMcLarenWard}, in the square-root denominator
convention.

\begin{proof}[Proof of Theorem~\ref{thm:valuation}]
If an odd prime \(p\) divides \(a_n\), then \(n\geq4\).
Set \(m=2n-3>0\). Equations~\eqref{eq:denominator-correspondence}
and~\eqref{eq:elliptic-valuation}, with \(u=p^j\), give
\[
 v_p(B_{mp^j})=v_p(a_n)+j.
\]
The integer \(mp^j\) is positive and odd, so its corresponding Somos
index is \(n_j=(mp^j+3)/2\). This proves the first assertion.

At \(p=2\), the reduced curve has exactly five points:
\[
 O,\quad(0,0),\quad(0,1),\quad(1,0),\quad(1,1).
\]
Thus the reduction of \(P\) has order \(5\).
Good reduction and the kernel of reduction give
\(2\mid B_m\) if and only if \(5\mid m\).
Since \(5P=(1/4,-5/8)\), one has \(v_2(B_5)=1\).
For odd \(m=5u\), multiplication by the odd integer \(u\) preserves
this valuation. Therefore \(v_2(B_m)=1\) for odd multiples of \(5\),
and is zero at all other odd indices. The condition
\(5\mid2n-3\) is \(n\equiv4\pmod5\).

At \(37\), the unique singular affine point is \((5,18)\).
The reduction of \(P\) lies in the smooth part. The addition law there
gives
\[
\begin{array}{c|rrrr}
m&1&2&4&8\\ \hline
[m]\overline P&(0,0)&(1,0)&(2,34)&(26,3)\\ \hline
m&16&18&19&38\\ \hline
[m]\overline P&(15,31)&(31,33)&(27,18)&O
\end{array}
\]
The slopes for the first four doublings are
\(36,2,20,20\), respectively, modulo \(37\).
Adding \(2\overline P\) to \(16\overline P\) gives \(18\overline P\)
with slope \(26\), and adding \(\overline P\) gives
\(19\overline P\) with slope \(13\).
The point \((27,18)\) is a smooth nonidentity point with
\(2y+1=0\), so it has order \(2\).
Since \(2\overline P\neq O\) and \(19\overline P\neq O\),
the order of \(\overline P\) is \(38\).
Points with smooth reduction form a subgroup, and reduction on this
subgroup is a homomorphism whose kernel is the formal neighborhood of
\(O\); see \cite[Proposition VII.2.1]{Silverman}.
Every multiple of \(P\) belongs to this subgroup. Hence
\(37\mid B_m\) if and only if \(38\mid m\).
An odd index \(m=2n-3\) cannot satisfy this condition.
\end{proof}

The same argument describes every prime-power divisibility index.

\begin{corollary}\label{cor:all-valuations}
Let \(p\neq2,37\) be prime and let \(d_p\) be the order of
\(\overline P\) in \(E(\mathbb F_p)\).
If \(d_p\) is even, then \(p\nmid a_n\) for every \(n\).
If \(d_p\) is odd, put \(w_p=v_p(B_{d_p})\). Then
\[
 v_p(a_n)=
 \begin{cases}
  0,&d_p\nmid 2n-3,\\
  w_p+v_p((2n-3)/d_p),&d_p\mid 2n-3.
 \end{cases}
\]
When \(d_p\) is odd, for every integer \(s\geq1\),
\[
 p^s\mid a_n
 \quad\Longleftrightarrow\quad
 d_p p^{\max(0,s-w_p)}\mid2n-3.
\]
\end{corollary}

\begin{proof}
Good reduction gives \(p\mid B_m\) exactly when \(d_p\mid m\).
For \(m=d_pu\), apply~\eqref{eq:elliptic-valuation};
then use~\eqref{eq:denominator-correspondence}.
Since \(d_p p^{\max(0,s-w_p)}\) is odd, the displayed divisibility
condition describes one residue class of \(n\) modulo that integer.
\end{proof}

\section{Three-term polynomial recurrences}\label{sec:three-term}
Let $x,y,z$ be algebraically independent. For integers
\[
0<p<q<r\le k/2,
\]
define $a_0=\cdots=a_{k-1}=1$ and
\begin{equation}\label{p6:rec}
a_na_{n-k}=x a_{n-p}a_{n-k+p}
 +y a_{n-q}a_{n-k+q}+z a_{n-r}a_{n-k+r}\qquad(n\ge k).
\end{equation}
These rational functions are nonzero: their values at positive real $x,y,z$
are positive, by induction. Thus the recurrence is defined for every $n$.

\begin{theorem}\label{p6:classification}
All terms of \eqref{p6:rec} belong to $\mathbb Z[x,y,z]$ if and only if
\begin{equation}\label{p6:good}
r=p+q\qquad\text{or}\qquad k=p+q+r.
\end{equation}
If neither equality holds and $N$ is the first index for which
$a_N\notin\mathbb Z[x,y,z]$, then
\[
2k\le N\le2k+p.
\]
In lowest terms, the denominator of $a_N$, normalized to be one of the
following primitive polynomials, is
\[
\begin{cases}
x+y+z,&N<2k+p,\\
x(x+y+z)+y+z,&N=2k+p.
\end{cases}
\]
\end{theorem}

The sufficiency in \eqref{p6:good} is the three-term Gale--Robinson
Laurent theorem of Fomin and Zelevinsky \cite[Theorem 1.4]{FZLaurent}.
For $r=p+q$, replace the third offset by $k-r$; the two factors in its
summand are interchanged, and $p+q+(k-r)=k$. Specializing the initial
Laurent variables to $1$ gives coefficients in $\mathbb Z[x,y,z]$.
We prove necessity, including the assertion about the first denominator,
in the following subsections.

\subsection{The first two possible denominators}
Put
\[
S=x+y+z,\qquad T=xS+y+z,\qquad b_t=a_{k+t}\quad(0\le t<k),
\]
and set $b_t=1$ for $t<0$. The first block consists of polynomials and
satisfies
\begin{equation}\label{p6:block}
b_t=xb_{t-p}b_{t-k+p}+yb_{t-q}b_{t-k+q}
       +zb_{t-r}b_{t-k+r}\quad(0\le t<k).
\end{equation}
In particular, $b_0=\cdots=b_{p-1}=S$ and $b_p=T$. For $0\le t<p$, let
\[
R_t=xb_{k+t-p}b_{t+p}+yb_{k+t-q}b_{t+q}
                  +zb_{k+t-r}b_{t+r}.
\]
Every index here is less than $k$. Directly from \eqref{p6:rec},
\begin{equation}\label{p6:window}
a_{2k+t}=\frac{R_t}{S}\quad(0\le t<p),\qquad
 a_{2k+p}=\frac{U}{ST},
\end{equation}
where
\begin{equation}\label{p6:U}
U=xR_0b_{2p}+S\bigl(yb_{k+p-q}b_{p+q}
                         +zb_{k+p-r}b_{p+r}\bigr).
\end{equation}
Consequently it suffices to prove that some $R_t$ is nonzero modulo $S$,
or that $U$ is nonzero modulo $T$.
The polynomials $S,T$ are coprime and primitive irreducibles:
$T=(x+1)S-x$, and, as a polynomial in $z$, its coefficients
$x+1$ and $x^2+(x+1)y$ are coprime.
If the first failure is in the first part of \eqref{p6:window}, its reduced
denominator is therefore $S$. Otherwise $S\mid R_0$, whence $S\mid U$,
and its reduced denominator is $T$. Gauss's lemma shows that polynomial
quotients here have integer coefficients. This also proves that the first
failure over $\mathbb Q[x,y,z]$ and over $\mathbb Z[x,y,z]$ is the same.

\subsection{A two-delay coefficient formula}\label{p6:two-delay}
For positive integers $p<q$, define
\[
C_n=1\ (n<0),\qquad C_n=x(C_{n-p}-C_{n-q})\ (n\ge0).
\]
Its generating function is
\begin{equation}\label{p6:Cgen}
\sum_{n\ge0}C_nu^n
 =\frac{-xu^p(1-u^{q-p})}{(1-u)(1-xu^p+xu^q)}.
\end{equation}
Indeed, summing the recurrence and collecting its negative-index terms
gives this identity. Expanding the geometric denominator, the coefficient
of $x^m$ is the negative of
$u^{mp}(1-u^{q-p})^m/(1-u)$. For $n\ge0$ and $m\ge1$, the identity
$\sum_{j=0}^{v}(-1)^j\binom mj=(-1)^v\binom{m-1}{v}$ for $0\le v<m$ gives
\begin{equation}\label{p6:Ccoeff}
[x^m]C_n=-(-1)^v\binom{m-1}{v},\qquad
v=\left\lfloor\frac{n-mp}{q-p}\right\rfloor,
\end{equation}
when $0\le v<m$; the coefficient is zero otherwise.
In particular, if $q\ge2p$ and $n\ge p$, then
$\deg C_n=\lfloor n/p\rfloor$ and its leading coefficient is $-1$.
If $q=p+d<2p$ and $n\ge0$, write $n=mp+u$, $0\le u<p$. Then
\begin{equation}\label{p6:Csupport}
C_n\ne0\quad\Longleftrightarrow\quad u<md.
\end{equation}
If $u<md$, then $v=\lfloor u/d\rfloor<m$ makes $[x^m]C_n$ nonzero.
Conversely, $u\ge md$ implies $n\ge mq$; every coefficient
of degree at most $m$ then vanishes by \eqref{p6:Ccoeff}, and no higher
degree is possible.

\subsection{The six-point identity on \texorpdfstring{$S=0$}{S=0}}\label{p6:six-point}
Suppose $r\ge2p$. Work in the domain
$\mathbb Q[x,y,z]/(S)$, and write $B_t=b_t\bmod S$.
Thus $B_t=1$ for $t<0$ and $B_t=0$ for $0\le t<p$.
Set
\[
d=q-p,\qquad f=r-q,\qquad e=k-q-r.
\]
The inequality $k\ge2r$ gives $e\ge f>0$.
For $0\le t<p$, define
\[
\begin{gathered}
h=\mathbf1_{t\ge d},\quad g=\mathbf1_{t<f},\quad i=\mathbf1_{t<e},\\
A=B_{e+d+t},\ G=B_{d+f+t},\ D=B_{e+d+f+t},\\
E=B_{d+t},\ F=B_{e+t},\ H=B_{f+t}.
\end{gathered}
\]
\begin{lemma}\label{p6:six}
In the quotient by $S$,
\begin{equation}\label{p6:K}
R_t=xyzK_t,\qquad
K_t=h(DE-AG)+(1-h)gD+EFH+iAH+gGF-gFH.
\end{equation}
\end{lemma}
\begin{proof}
The recurrence \eqref{p6:block} gives
\[
\begin{aligned}
B_{t+p}&=-x-hy,& B_{k+t-p}&=yDE+zAG,\\
B_{k+t-q}&=x(1-h)D+zFH,&B_{t+q}&=xE+zgi,\\
B_{k+t-r}&=xA+ygF,& B_{t+r}&=xG+yiH.
\end{aligned}
\]
For example, the missing summand in $B_{k+t-p}$ contains $B_t=0$;
the small factors in the other two equations are either $0$ or $1$,
according to the displayed indicators. The bound $t+p<2p\le r$
justifies the first equation. Also $gi=g$, since $e\ge f$.
Substitution in $R_t$ and use of $x+y+z=0$ gives \eqref{p6:K}.
The points $A,G,E,F,H$ all have indices less than $k-r$.
Only $D$ can encounter the nonlinear part of \eqref{p6:block}.
\end{proof}
Because $xyz$ is nonzero in this domain, it is enough to prove that
one $K_t$ is nonzero. A nonzero specialization of $K_t$ to any coefficient
axis suffices.

\begin{lemma}\label{p6:full-base}
If $r\ge2p$, specialize $y=0,z=-x$ in the first block. The resulting
polynomial $B_t$ is nonzero for every $p\le t<k$.
\end{lemma}
\begin{proof}
For $p\le t<k-p$, the $p$ summand is $xB_{t-p}$.
When the $r$ summand has a negative index, it has lower degree than
$\lfloor t/p\rfloor$, except that the initial interval $p\le t<2p$
gives $B_t=-x$ directly. When both its indices are nonnegative and outside
the zero block, its degree is at most
$1+\lfloor(2t-k)/p\rfloor$.
This is strictly less than $\lfloor t/p\rfloor$ for $t\le k-2p$.
For $k-2p<t<k-p$, its two predecessors and the $p$ predecessor lie below
$k-2p$ and have leading coefficient $-1$. Hence this summand adds another
negative leading coefficient if it reaches the largest degree.
Induction gives degree $\lfloor t/p\rfloor$ and leading coefficient
$-1$ or $-2$ throughout $p\le t<k-p$.
For $k-p\le t<k$, the $p$ summand vanishes, while both indices of the
$r$ summand lie in $[p,k-2p-1]$. Its product, multiplied by $-x$, has
leading coefficient $-1$ and is nonzero.
\end{proof}

If $k<p+q+r$, then $f\le e<p$.
At $t=0$, $F=H=0$, $h=0$ and $g=i=1$ in \eqref{p6:K}, so $K_0=D$.
Its index $k-p-q=e+r-p$ lies in $[p,k-1]$.
Lemma~\ref{p6:full-base} proves $K_0\ne0$.
Thus, for $r\ge2p$, only $k>p+q+r$ remains to be considered outside
the two families \eqref{p6:good}.

\subsection{The region \texorpdfstring{$2p\le r<p+q$}{2p <= r < p+q}}
First suppose $r=2p$ and put $d=q-p$, $e=k-q-2p>p$.
At $y=0$, the linear $p,2p$ sequence is constant on blocks of length $p$,
with block values $P_0=0$, $P_1=-x$,
$P_m=x(P_{m-1}-P_{m-2})$ for $m\ge2$.
Their leading terms are $-x^m$ for $m\ge1$.
If $e\ge2p$, equation \eqref{p6:K} at $t=0$ gives
$K_0=-xC_{e-p}\ne0$ on this axis.
If $e=p+a$ with $1\le a<p$, the following choices cover all possibilities:
\begin{center}
\begin{tabular}{lll}
\toprule
Condition&Specialization and index&Nonzero value or coefficient\\
\midrule
$a\ge2d$&$x=0$, $t=0$&$K_0=-y^2$\\
$d\le a<2d$&$z=0$, $t=0$&$K_0=x^2$\\
$a<d$, $a>2d-p$&$z=0$, $t=d-a$&$K_t=x^2$\\
$a<d$, $a\le2d-p$&$z=0$, $t=p-1$&$[x^2]K_t=-1$\\
\bottomrule
\end{tabular}
\end{center}
Here are the coefficient checks. In the first row $K_0=B_{2p+a}$ and
$2q\le2p+a<q+2p$, giving $-y^2$ from the $q,2p$ recurrence.
In the next two rows \eqref{p6:K} reduces to
$-xC_{e+t-d}$, whose indicated index lies in $[p,q)$.
For the last row $2d>p$, and \eqref{p6:K} gives
\[
K_{p-1}=-x\bigl(C_{2p+a+d-1}-C_{2p+a-d-1}\bigr).
\]
The second index lies in $[p,q)$, whereas the first is at least $q$;
\eqref{p6:Ccoeff} says that their coefficients of $x$ are respectively
$-1$ and $0$. All the indices used on the $z=0$ axis are less than
$k-q=e+2p$, so that the linear recurrence applies.

Now let $2p<r<p+q$. If $q\ge2p$, take $t=p-1$ and specialize $z=0$.
With $n=e+p-1\ge2p$, \eqref{p6:K} becomes
\[
K_{p-1}=-x\bigl(C_{n+q-p}+C_{q-1}C_n\bigr).
\]
Write $q=Mp+b$ with $1\le b\le p$ and
$M=\lfloor(q-1)/p\rfloor$, and $n=mp+u$ with $m\ge2$, $0\le u<p$.
Then $C_{q-1}=-(x+\cdots+x^M)$.
If $u+b<p$, the product in parentheses has uniquely largest degree.
If $u+b\ge p$, formula \eqref{p6:Ccoeff} gives the following first
nonzero term after cancellation of the largest terms:
\begin{center}
\begin{tabular}{ll}
\toprule
Condition&Coefficient or identity for $J=C_{n+q-p}+C_{q-1}C_n$\\
\midrule
$M\ge3$&$[x^{m+M-1}]J=1$\\
$M=1$ ($q=2p$)&$J=-xC_{n-p}$\\
$M=2$, $u<b$&$[x^{m+1}]J=1$\\
$M=2$, $u\ge b$, $m>2$&$[x^{m+1}]J=2-m$\\
$M=m=2$, $u\ge b$&$J=x^2$\\
\bottomrule
\end{tabular}
\end{center}
For the last identity the two polynomials are
$C_n=-x^2$ and $C_{n+q-p}=-x^4-x^3+x^2$;
all other rows follow by using $v=0$ or $1$ in \eqref{p6:Ccoeff}
for the two largest possible degrees. Each row is nonzero.

If $q<2p$, write $q=p+d$, $r=2p+\delta$ with $0<\delta<d<p$,
and use the $y=0$ axis. At $t=p-1$, the six-point values satisfy
$E=H=-x$, $G=-x-x^2$, and
$D=xC_{n+\delta}$, where $C_n$ is the linear $p,r$ sequence
and $n=e+p-1$.
The $r$ summand in $D$ vanishes because its small factor is $B_{f-1}=0$.
Thus
\[
K_{p-1}=x^2\bigl(C_n+C_{n+d}-C_{n+\delta}\bigr).
\]
Write $n=mp+u$, $m\ge2$, $0\le u<p$.
If the three indices stay in one $p$ block, the leading coefficient in
parentheses is $-1$. If only $n+d$ crosses to the next block, its largest
term is unique. If both shifted indices cross, their leading terms cancel;
\eqref{p6:Ccoeff} gives coefficient $-1$ or $m-1$ at $x^m$.
These values are nonzero. This settles $2p\le r<p+q$.

\subsection{A linear kernel for \texorpdfstring{$q\ge2p$}{q >= 2p}}\label{p6:kernel-section}
We next prove the remaining $S$ obstruction when $r>p+q$ and $q\ge2p$.
Here $e\ge f>p$.
On the $z=0$ axis, all six entries in \eqref{p6:K} are values of the
linear $p,q$ sequence. For $0\le t<p$, put
\[
\begin{gathered}
E=C_{q-p+t},\quad F=C_{e+t},\quad H=C_{f+t},\\
A=C_{e+q-p+t},\quad G=C_{f+q-p+t},\quad D=C_{e+f+q-p+t}.
\end{gathered}
\]
The specialized kernel is
\begin{equation}\label{p6:linearK}
K_t=D+EFH+AH+GF-FH.
\end{equation}
We show that these $p$ polynomials cannot all be zero.

Write $e=\alpha p+a$, $f=\beta p+b$, $q-p=\gamma p+c$,
where $0\le a,b,c<p$. Suppose first $a,b>0$ and, by symmetry, $a\le b$.
After subtracting the common degree $\alpha+\beta+\gamma$, the degrees
of $D,EFH,AH,GF$ are respectively
\[
\begin{split}
&\left\lfloor\frac{a+b+c+t}{p}\right\rfloor,\quad
\left\lfloor\frac{a+t}{p}\right\rfloor+
\left\lfloor\frac{b+t}{p}\right\rfloor+
\left\lfloor\frac{c+t}{p}\right\rfloor,\\
&\left\lfloor\frac{a+c+t}{p}\right\rfloor+
\left\lfloor\frac{b+t}{p}\right\rfloor,\quad
\left\lfloor\frac{b+c+t}{p}\right\rfloor+
\left\lfloor\frac{a+t}{p}\right\rfloor.
\end{split}
\]
Their leading coefficients are $-1,-1,1,1$. The term $-FH$ is of
smaller degree than $EFH$.
Let $w=(c+t)\bmod p$. Comparing the four floors, the sum of leading
coefficients at their largest degree vanishes only for the following $w$:
\begin{center}
\begin{tabular}{ll}
\toprule
Range of $t$&Allowed $w$\\
\midrule
$[0,p-b)$&$[0,p-a-b)\cup[p-b,p-a)$\\
$[p-b,p-a)$&$[0,p-a-b)\cup[p-b,p-a)\cup[2p-a-b,p)$\\
$[p-a,p)$&$[p-b,p-a)\cup[2p-a-b,p)$\\
\bottomrule
\end{tabular}
\end{center}
Intervals are intersected with $[0,p)$.
For verification, put $A_0=\mathbf1_{t\ge p-a}$ and
$B_0=\mathbf1_{t\ge p-b}$. The four degrees, after removing their common
$\lfloor(c+t)/p\rfloor$, are
\[
\left\lfloor\frac{a+b+w}{p}\right\rfloor,\quad A_0+B_0,\quad
\mathbf1_{w\ge p-a}+B_0,\quad\mathbf1_{w\ge p-b}+A_0;
\]
the table is obtained by taking $(A_0,B_0)=(0,0),(0,1),(1,1)$.
If all $t$ gave cancellation, rotating the first interval by $c$ forces
it into $[p-b,p-a)$: its other allowed component has smaller length.
Similarly the last interval must rotate into the same middle component.
The resulting inequalities are
\[
p-b\le c\le b-a,\qquad p+a-b\le c\le p-a.
\]
They imply $a<p/2<b$. The middle interval, of length $b-a$, also cannot
fit in either outside component of its allowed set; their lengths are
strictly smaller. Components are separated by positive gaps, including
across the endpoint $0$, so a rotated interval cannot straddle two of
them. Hence the middle interval must rotate to itself, giving $c=0$,
in contradiction to $c\ge p-b>0$.

It remains to treat one zero residue. By symmetry take
$e=\alpha p$ with $\alpha\ge2$.
Initially put $t=p-1$, write $H=C_{hp+w}$ with $h\ge2$, $0\le w<p$,
and set
\[
J_n=C_{n+\alpha p}+FC_n.
\]
Equation \eqref{p6:linearK} reads
\begin{equation}\label{p6:JK}
K_t=J_{f+q-p+t}+H J_{q-p+t}-FH.
\end{equation}
All coefficient calculations below use \eqref{p6:Ccoeff}.

If $q\ge3p$, every $C_n$ of degree $m\ge2$ begins
$-x^m-x^{m-1}+\cdots$. Thus $J_n$ has leading coefficient $1$
and degree $\alpha+\deg C_n-1$.
Let $g=\lfloor(q-p+t)/p\rfloor$ and
$j=\lfloor(f+q-p+t)/p\rfloor$.
If $j\ne g+h$, the first two terms in \eqref{p6:JK} have different
degrees, and their larger degree exceeds that of $FH$.
If $j=g+h$, their next coefficients give a nonzero value $-1$.
Here are the endpoint checks of that assertion. Write
$F=-x^\alpha(1+x^{-1}+B_2x^{-2}+\cdots)$.
For $q-p=\gamma p+c$ with $\gamma\ge3$, the next coefficients of the two
$J$ terms, before multiplication by $H$, are both $B_2+1$.
For $\gamma=2,c>0$, degree equality forces the relevant residues below
$c$, and the same values occur. For $\gamma=2,c=0$, they are
$B_2+\alpha$ for $J_{q-p+t}$ and $B_2+\alpha+1$ for
$J_{f+q-p+t}$; their combination cancels, but $-FH$
contributes $-1$ at exactly this degree.
These values can also be read directly from the following expansion.
For $n=mp+v$, $m\ge2$, $0\le v<p$, write
$C_n=-x^m(1+x^{-1}+c_2(n)x^{-2}+\cdots)$. Then $c_2(n)=0$ for
$m=2$. For $m\ge3$, it is $1$ if $q-p\ge3p$, and, when
$q-p=2p+c$, it is $1$ for $v<c$ and $3-m$ for $v\ge c$.
The coefficient following the leading term of $J_n$ is
$B_2+c_2(n)+1-c_2(n+\alpha p)$, which gives all three cases above.

If $q=2p$, let $H_{-1}=0,H_0=1$ and
$H_m=xH_{m-1}-xH_{m-2}$ for $m\ge1$.
Then $C_n=-xH_{\lfloor n/p\rfloor-1}$ for $n\ge p$, and
\begin{equation}\label{p6:secondorder}
K_{p-1}=-x^3H_{\alpha-2}H_{h-2}\ne0.
\end{equation}
For a direct proof of the identity, keep $h$ fixed. Both sides satisfy
the same second-order recurrence in $\alpha$. At $\alpha=1$ the kernel
is zero, and at $\alpha=2$ it is $x^2C_{(h-1)p}=-x^3H_{h-2}$.
These initial values prove \eqref{p6:secondorder}; $H_m$ is monic for
every $m\ge0$.

Finally suppose $q=2p+c$, $0<c<p$.
At $t=p-1$, $E=-x^2-x$ and
$F=-x^\alpha(1+(2-\alpha)x^{-1}+B_2x^{-2}+\cdots)$.
If $\alpha\ge3$ and $w<p-c$, the term $HJ_{q-p+t}$ in
\eqref{p6:JK} has uniquely largest degree, with coefficient $\alpha-2$.
If $w\ge p-c$, the leading terms cancel and the next coefficient is
$(\alpha-2)c_1(H)$, where
$H=-x^h(1+c_1(H)x^{-1}+\cdots)$.
Formula \eqref{p6:Ccoeff} shows this can vanish only when
$h=2$ and $w\ge c$.
In that case write $f=p+b$, where
$\max(c,p-c)<b\le p$, and choose $t=p-b$.
Then $0\le t<\min(c,p-c)$, $E=-x$, $H=-x^2-x$, and
\[
J_{q-p+t}=\alpha x^\alpha+x^{\alpha-1}+\cdots,\qquad
J_{f+q-p+t}=(\alpha+1)x^{\alpha+2}+2x^{\alpha+1}+\cdots.
\]
The coefficient of $x^{\alpha+1}$ in the kernel is
$2-(\alpha+1)-2=-\alpha-1$.

For $\alpha=2$, two applications of the recurrence give, at $t=p-1$,
\[
D=x^2G-2x^2H+x^2C_{f-c-1},\qquad K_{p-1}=x^2C_{f-c-1}.
\]
This is nonzero if $f\ge p+c+1$.
Otherwise $f=p+b$, $1\le b\le c$. Choose $t=c-b$ and put
$\eta=\mathbf1_{2c-b\ge p}$, $\theta=\mathbf1_{2c\ge p}$.
The first few blocks give
\[
E=-x-\eta x^2,\quad H=-x,\quad F=-x^2-x,\quad
G=-x^2-\theta x^3.
\]
Using the recurrence in \eqref{p6:JK} now gives
$K_t=-xG+x^2E-x^2=-x^2+(\theta-\eta)x^4\ne0$.
The linear kernel is therefore nonzero for some $t$ in every case.

\subsection{Restriction to the divisor \texorpdfstring{$T=0$}{T=0}}\label{p6:T-prelim}
For the remaining regions, set
\[
s=\frac{x}{1+x},\qquad z=z_0-y,\qquad z_0=-xs,
\]
so that $S=s$ and $T=0$. We work in $\mathbb Q(x)[y]$.
A nonzero coefficient of $U$ after this substitution proves $T\nmid U$.
Write $u_t=b_t|_{y=0}$ after the substitution, and define the auxiliary
linear sequence
\[
l_t=1\ (t<0),\qquad l_t=xl_{t-p}+z_0l_{t-r}\ (t\ge0).
\]
Summing its recurrence gives
\begin{equation}\label{p6:lgen}
\sum_{t\ge0}l_tv^t
 =\frac1{1-v}-\frac1{(1+x)(1-v)(1-xv^p-z_0v^r)}.
\end{equation}
For later use put $A_m=1+x+\cdots+x^{m-1}$ for $m\ge1$ and $A_0=0$.
For $0\le t<r$, the values are constant on $p$ blocks:
\begin{equation}\label{p6:Um}
l_t=U_{\lfloor t/p\rfloor},\qquad
U_0=s,\quad U_m=-xsA_{m-1}\quad(m\ge1).
\end{equation}
This follows from $U_m=xU_{m-1}+z_0$, starting with $U_0=s$.

\subsection{The region \texorpdfstring{$r<2p$}{r < 2p}}\label{p6:small-r}
Here the allowed equality $r=p+q$ is impossible. Along $T=0$,
\[
b_t=s\ (0\le t<p),\quad b_t=0\ (p\le t<q),\quad
b_t=y(s-1)\ (q\le t<r).
\]
Put $h=k+p-q-r$ and
\[
\theta=\begin{cases}s&k\le2p+r,\\1&k>2p+r,\end{cases}\quad
\eta=\begin{cases}s&k\le2p+q,\\1&k>2p+q,\end{cases}\quad
\psi=\begin{cases}s&k\le p+q+r,\\1&k>p+q+r.\end{cases}
\]
The first-block recurrence gives
\[
\begin{gathered}
u_{2p}=z_0s\theta,\qquad [y]b_{2p}=s(\eta-\theta),\\
u_{p+r}=x\theta u_r,\qquad [y]b_{p+r}=x\theta[y]b_r,\\
u_{p+q}=z_0s\psi,\qquad u_{k+p-q}=xs u_{k-q},\\
b_{k+p-r}=xs b_{k-r}+ys b_h.
\end{gathered}
\]
For instance, the three small factors in the last equation have indices
$2p-r,p+q-r,p$; their values are $s,s,0$.
In $R_0$ the $p$ summand vanishes, while the $q$ summand is divisible by
$y^2$. Thus $R_0=zb_{k-r}b_r+O(y^2)$.
Substituting the displayed equations in \eqref{p6:U}, every derivative
of $b_r$ or $b_{k-r}$ has the factor $z_0+xs=0$.
The remaining coefficient is
\begin{equation}\label{p6:small-U}
[y]U=xz_0s\bigl(u_r(\eta-\theta)u_{k-r}
       +s^2\psi u_{k-q}+s\theta u_ru_h\bigr).
\end{equation}

The base sequence $u_t$ is related to $l_t$ by
\begin{equation}\label{p6:small-boundary}
u_t=\begin{cases}
l_t,&t<k-r,\\
l_t+s^2l_{t-r},&k-r\le t<k-p,\\
s l_t,&k-p\le t<k-r+p,\\
xs u_{t-p},&k-r+p\le t<k.
\end{cases}
\end{equation}
The $r$ summand acquires its factor $s$ at $k-r$, the $p$ summand
acquires its factor $s$ at $k-p$, and the $r$ summand vanishes at
$k-r+p$. Before the last interval both predecessors are before the
first altered boundary; use $z_0(s-1)=s^2$ to obtain the middle two lines.
The early linear values needed below are
\[
l_t=\begin{cases}
s,&0\le t<p,\\
0,&p\le t<r,\\
s^2,&r\le t<2p,\\
z_0s,&2p\le t<p+r,
\end{cases}\qquad l_{p+r}=xs^2.
\]

If $2r\le k\le2p+r$, let $\delta=\mathbf1_{h\ge r}$.
Except at the boundary specified after the table, the bracket in
\eqref{p6:small-U} is as follows:
\begin{center}
\begin{tabular}{ll}
\toprule
Condition&Bracket in \eqref{p6:small-U}\\
\midrule
$k<2p+q$&$s^5[1+(1+\delta)s]$\\
$k=2p+q$&$s^6(\delta-x)$\\
$2p+q<k<2p+r$&$s^4[1+(\delta-x-1)s^2]$\\
$k=2p+r$&$s^5(\delta s-x)$\\
\bottomrule
\end{tabular}
\end{center}
To verify the table, use
\[
u_h=\delta s^2,\qquad
u_{k-r}=\begin{cases}s^2(1+s)&k<2p+r,\\-xs^3&k=2p+r,\end{cases}
\]
and
$u_{k-q}=s^2(1+s)$ for $k<2p+q$, and $u_{k-q}=-xs^3$ otherwise.
Usually $u_r=s^2$; at $k=2r$ it is $s^2(1+s)$ and $u_h=0$.
When $k=2r>2p+q$, the third row is accordingly replaced by
\[
s^4\bigl((1-s)(1+s)^2-xs^2\bigr).
\]
Every displayed rational function is nonzero: the brackets with constant
term $1$ retain that term at $x=0$, and the other cases are immediate
for $\delta=0,1$.

For $2p+r<k\le p+q+r$, put $N=k-q$ and $d_0=r-p$.
The bracket in \eqref{p6:small-U} is
\[
s^3(l_N+l_{N-d_0}+s^2l_{N-r}).
\]
Here $2p<N\le p+r$. If $N<p+r$, the expression in parentheses is
$s^2(z_0+\delta)$ for $\delta=0$ or $1$, and is nonzero.
At $N=p+r$ it is $xs^2+z_0s=0$; this is precisely $k=p+q+r$.

For $k>p+q+r$, the bracket is $s^2g_N$, where
\begin{equation}\label{p6:gN}
g_N=l_N+s l_{N-r+p}+s^2l_{N-r},\qquad N=k-q>p+r.
\end{equation}
We verify that $g_N\ne0$ for all these $N$.
Let $\epsilon=x+1$ and write $N=jr+h$, $0\le h<r$.
Expanding \eqref{p6:lgen} according to the number of $r$ steps shows
that the coefficient of $\epsilon^{-j-1}$ in $l_{jr+h}$ is
\begin{equation}\label{p6:small-pole}
L_j(h)=(-1)^{j+1}c_j(h),\qquad
c_j(h)=\begin{cases}1&h<p,\\-j&h\ge p.\end{cases}
\end{equation}
Indeed the layer with $j$ such steps is
\[
\frac{(-1)^j\epsilon^{-j}(1-\epsilon)^{2j}v^{jr}}
 {(1+(1-\epsilon)v^p)^{j+1}},
\]
multiplied by $-\epsilon^{-1}/(1-v)$.
Because $h<r<2p$, its residual coefficient uses at most one $p$ step.
All lower layers have smaller poles.
If $h<r-p$, then $N>p+r$ forces $j\ge2$, and the last term of
\eqref{p6:gN} has a unique pole of order $j+2$.
If $h\ge r-p$, the coefficient at that order is
$2(-1)^j$ for $h<p$, and $(2-j)(-1)^j$ for $h\ge p$.
Thus only $j=2$, $p\le h<r$ remains.

The next pole coefficient of $l_{jr+h}$ is
\[
M_j(h)=(-1)^{j+1}\bigl(-2jc_j(h)+(j+1)\mathbf1_{h\ge p}\bigr)
       +(-1)^j\sum_{a=0}^{\lfloor(r+h)/p\rfloor}
                  (-1)^a\binom{j-1+a}{a}.
\]
The first summand comes from the linear term in $\epsilon$ in the
highest layer; the sum comes from the next layer.
For $j=2$, $h\ge p$, the three terms in \eqref{p6:gN} contribute
$2,-7,5$ to the pole of order $3$ when $r+h<3p$, and $2,-7,6$
when $r+h\ge3p$. The latter sum is $1$.
In the remaining range $r+h<3p$, define
\[
H_t=\sum_{\substack{a,b\ge0\\ap+br\le t}}\binom{a+b}{a}x^a z_0^b,
\qquad l_t=1-\frac{H_t}{1+x}.
\]
Only $b=0,1,2$ occur, and $m=\lfloor N/p\rfloor$ is $3$ or $4$.
The three finite sums are
\[
\begin{aligned}
H_N&=\sum_{a=0}^{m}x^a+z_0(1+2x+3x^2)+z_0^2(1+3x),\\
H_{N-r+p}&=1+x+x^2+x^3+z_0(1+2x+3x^2)+z_0^2,\\
H_{N-r}&=1+x+x^2+z_0(1+2x).
\end{aligned}
\]
Their bounds follow from $N=2r+h$, $p\le h<r$, $r+h<3p$.
Substitution gives $g_N=x^4/(1+x)^2$ for $m=3$ and
$g_N=-x^5/(1+x)^2$ for $m=4$. This proves the required nonvanishing
throughout $r<2p$.

\subsection{The region \texorpdfstring{$p<q<2p$, $r>p+q$}{p < q < 2p, r > p+q}}\label{p6:last-wedge}
This is the only remaining parameter region. Set
\[
d=q-p,\qquad f=r-q>p,\qquad e=k-q-r\ge f,
\]
and retain the $T=0$ notation from Subsection~\ref{p6:T-prelim}.
Since $r>p+q$, the first-block equations give
\[
\begin{gathered}
b_p=0,\quad b_q=y(s-1),\quad b_{2p}=z_0+y(s-1),\quad
u_{p+q}=z_0,\\
b_{k+p-r}=xb_{k-r}+yb_{e+p},\qquad
b_{p+r}=xb_r+yb_{p+f},\\
u_{k+p-q}=xs u_{k-q}+z_0u_{e+p}u_{p+f}.
\end{gathered}
\]
As in \eqref{p6:small-U}, substitution in $U$ cancels the derivative
terms containing $z_0+xs$. It gives
\begin{equation}\label{p6:Q}
[y]U=xz_0Q,\quad
Q=(su_r-V)u_{k-r}+sV u_{e+p}+s^2u_{k-q},\quad
V=u_r-su_{p+f}.
\end{equation}
For explicit verification of the cancellation, write
$R_0=zb_{k-r}b_r+O(y^2)$ and insert the preceding two equations for
$b_{k+p-r},b_{p+r}$ into \eqref{p6:U}; the coefficients multiplying
$[y]b_r$ and $[y]b_{k-r}$ both vanish. The remaining terms factor as
$xz_0$ times the displayed $Q$.

Write $f=\beta p+b$, $0\le b<p$. The precise boundary formulas are
\begin{equation}\label{p6:last-boundary}
\begin{aligned}
u_{k-r}&=l_{e+q}+s^2l_{e-f}
          =x(l_{e+d}-s^2l_{e-f}),\qquad u_{e+p}=l_{e+p},\\
u_{k-q}&=l_{e+r}+s^2\sum_{i=0}^{\beta}x^iA_{\beta-i+1}l_{e-ip}.
\end{aligned}
\end{equation}
To obtain the last equation, the interval from $k-r$ to $k-q$ has length
$f<r$, so every $r$ predecessor stays before the altered boundary.
At a point with small-factor block index $m$, the difference from the
linear recurrence is
$z_0(U_m-1)l_{t-r}=s^2A_{m+1}l_{t-r}$.
Propagation by $i$ steps of length $p$ gives the stated finite sum.
Also $u_r=l_r$ if $e>f$, whereas $u_r=l_r+s^3$ if $e=f$.

\subsubsection{The range \texorpdfstring{$e<r$}{e < r}}
At $e=f$, $u_{k-r}=u_r$ has a pole of order $3$ at $x=-1$ with
coefficient $-1$, and $su_r-V$ has a pole of order $4$ with coefficient
$1$. Their product has order $7$, while the other terms of $Q$ have
order at most $5$.
If $f<e<r-d$, then $0<e-f<p$ and $l_{e-f}=s$.
Now $u_{k-r}$ and $su_r-V$ each have a pole of order $3$ with coefficient
$-1$, producing the unique pole of order $6$ in $Q$.
Thus only
\[
e=r-v,\qquad1\le v\le d
\]
requires another calculation.

Write
\[
\begin{gathered}
f=\beta p+b,\quad c=\mathbf1_{b+d\ge p},\quad
\rho=b+d-cp,\quad r=(\beta+1+c)p+\rho,\\
H=\mathbf1_{\rho\ge v},\quad C=\mathbf1_{\rho+d-v\ge p},\quad
\gamma=\left\lfloor\frac{2\rho-v}{p}\right\rfloor,\quad h=c+H.
\end{gathered}
\]
Here $h$ is $1$ or $2$. The possible $(c,H,C,\gamma)$ are the eight rows
in the next table. To check completeness, $c=0$ implies $\rho\ge d\ge v$
and $H=1$; then $C=1$ implies $\gamma=1$. If $c=H=1$, then
$\rho<d$ and $\gamma=1$ implies $C=1$. If $c=1,H=0$, then $C=0$
and $\gamma=-1$ or $0$.
By \eqref{p6:Um} and \eqref{p6:last-boundary},
\begin{equation}\label{p6:eight-values}
\begin{aligned}
u_r&=U_{\beta+1+c}+s^2,&
 u_{k-r}&=x(U_{\beta+1+c+C}+s^2),\\
u_{e+p}&=U_{\beta+1+c+H}+s^2,&
 u_{p+f}&=U_{\beta+1},\\
u_{k-q}&=U_{2\beta+2+2c+\gamma}
                  +s^2(T_{\beta+h}-xsZ_{\beta,h}),
\end{aligned}
\end{equation}
where
\[
\begin{aligned}
T_m&=\sum_{j=0}^{m}(j+1)x^j
 =\frac{1-(m+2)x^{m+1}+(m+1)x^{m+2}}{(1-x)^2},\\
Z_{\beta,h}&=\sum_{i=0}^{\beta}x^i A_{\beta-i+1}A_{\beta+h-i-1}\\
 &=\frac{(1+x^{\beta+h})A_{\beta+1}
        -(\beta+1)(x^{\beta+1}+x^{\beta+h-1})}{(1-x)^2}.
\end{aligned}
\]
The first identity is the derivative of a finite geometric sum; for the
second, expand each $A_m=(1-x^m)/(1-x)$ and sum its four terms.
For $r\le n<2r$, the expansion of \eqref{p6:lgen} contains at most one
$r$ step, giving $l_n=U_{\lfloor n/p\rfloor}+s^2T_{\lfloor(n-r)/p\rfloor}$;
this proves \eqref{p6:eight-values}.

Here is a polynomial certificate for the calculation of all eight rows.
Put $B=x^\beta$ and $D_0=(x-1)^3(x+1)^5$. Substituting
\eqref{p6:eight-values} into \eqref{p6:Q} gives
\begin{equation}\label{p6:eight-cert}
D_0Q=x^8(2x-1)+BP_1+B^2P_2.
\end{equation}
The complete coefficients are specified below. Define
\[
\begin{aligned}
L_1&=x^6(x-1)(\beta x^2+\beta x-2x^2-x-1),\\
L_2&=x^6(x-1)(\beta x^2+\beta x-x^3-x^2-2),\\
L_3&=x^7(x-1)(\beta x^2+\beta+x^2-4x),\\
L_4&=x^7(x-1)(\beta x^2+\beta-x^3+2x^2-3x-1),\\
M_1&=x^5-x^4-2x^3+2x^2+2x-1,\\
M_2&=x^4-x^3-2x^2+2x+1.
\end{aligned}
\]
\begin{center}
\begin{tabular}{c rrrr ll}
\toprule
Row&$c$&$H$&$C$&$\gamma$&$P_1$&$P_2$\\
\midrule
A&0&1&0&0 &$L_1$&$-x^6$\\
B&0&1&0&1 &$L_1$&$-x^5M_1$\\
C&0&1&1&1 &$L_2$&$-x^6$\\
D&1&1&0&0 &$L_3$&$-x^7$\\
E&1&1&1&0 &$L_4$&$-x^7$\\
F&1&1&1&1 &$L_4$&$-x^8M_2$\\
G&1&0&0&$-1$ &$L_2$&$-x^6$\\
H&1&0&0&0 &$L_2$&$-x^7M_2$\\
\bottomrule
\end{tabular}
\end{center}
This certificate can be checked by multiplication using the two finite-sum
identities above; it contains the full dependence on $\beta$.
Since $x^6\mid P_1$ and $x^5\mid P_2$, equation
\eqref{p6:eight-cert} proves $Q=x^8+O(x^9)$ for every $\beta\ge3$.
For $\beta=1,2$, the same certificate gives
\begin{center}
\begin{tabular}{cll}
\toprule
Row&$\beta=1$&$\beta=2$\\
\midrule
A&$-x^7/(1+x)^5$&$0$\\
B&$-x^7(x^2+2x+2)/(1+x)^5$&$-x^9/(1+x)^3$\\
C&$-x^7(x+2)/(1+x)^5$&$-x^8/(1+x)^4$\\
D&$2x^8/(1+x)^5$&$x^8(3x+1)/(1+x)^5$\\
E&$-x^8(x-1)/(1+x)^5$&$-x^8(x^2-2x-1)/(1+x)^5$\\
F&$-x^8(x^3+2x^2+2x-1)/(1+x)^5$&
$-x^8(x^5+2x^4+x^3+x^2-2x-1)/(1+x)^5$\\
G&$-x^7(x+2)/(1+x)^5$&$-x^8/(1+x)^4$\\
H&$-x^7(x^3+2x^2+2x+2)/(1+x)^5$&$-x^8(x^3+x^2+1)/(1+x)^4$\\
\bottomrule
\end{tabular}
\end{center}
The sole zero case is row A with $\beta=2$. Its parameter description is
\begin{equation}\label{p6:thin-zero}
f=2p+b,\qquad r=3p+d+b,\qquad e=3p+a,
\qquad b\le a<b+d,\quad a+b+d<p.
\end{equation}
Indeed $a=b+d-v$, and the condition $\gamma=0$ is
$2b+2d-v<p$; it also forces the other row-A conditions.

We exclude \eqref{p6:thin-zero} using $S$.
Specialize $z=0,y=-x$ in the six-point kernel and use the linear $p,q$
sequence $C_n$. For $d\le t<p-d$, one has $E=C_{d+t}=0$, $h=1$ and
$g=i=1$. Write $G=C_{f+d+t}$ and $A=C_{e+d+t}$.
Equation \eqref{p6:K} then factors as
\[
K_t=-AG+AH+GF-FH=-(A-F)(G-H).
\]
The recurrence gives $C_{n+q}=x(C_{n+d}-C_n)$, so
\begin{equation}\label{p6:middle-product}
K_t=-\frac{C_{e+q+t}C_{f+q+t}}{x^2}.
\end{equation}

If $b\ge d$, choose $t=p-b-1$.
The inequalities in \eqref{p6:thin-zero} imply $p>3d$ and
$d\le t<p-d$. The two indices in \eqref{p6:middle-product} are
$5p+a-b+d-1$ and $4p+d-1$, whose $p$ residues are less than $2d$
and $d$. Both polynomials are nonzero by \eqref{p6:Csupport}.
If $b<d$ and $p>2d$, take $t=d$. The indices are
$4p+a+2d$ and $3p+b+2d$. Before reducing modulo $p$, their excesses
are less than $4d$ and $3d$; crossing a $p$ block only decreases the
residue and increases the block number. Again both are nonzero.

Finally, if $p\le2d$, then $a+b<d$. At $t=0$, $E=0$ and
$K_0=D+AH+GF-FH$. Formula \eqref{p6:Ccoeff} gives
\[
\begin{gathered}
H=-x^2,\quad G=x^2,\quad A=2x^3,\quad
F=-x^3+\eta x^2,\qquad \eta=\mathbf1_{p+a<2d},\\
D=4x^5+\delta x^4,\qquad
\delta=\begin{cases}-3&p+a+b+d<3d,\\1&p+a+b+d\ge3d.\end{cases}
\end{gathered}
\]
There are no lower coefficients: for example the potential cubic
coefficient of $D$ vanishes because $2p+a+b+d>3d$.
Thus $K_0=(\delta+2\eta)x^4\ne0$.
This finishes $e<r$.

\subsubsection{The range \texorpdfstring{$e\ge r$}{e >= r}}
Write $e=jr+h$, where $j\ge1$ and $0\le h<r$.
Expansion of \eqref{p6:lgen} at $\epsilon=x+1=0$ gives the highest
possible pole coefficient
\begin{equation}\label{p6:general-pole}
[\epsilon^{-j-1}]l_{jr+h}=(-1)^{j+1}\mathcal C_j(a),\quad
 a=\lfloor h/p\rfloor,\quad
 \mathcal C_j(a)=\sum_{v=0}^a(-1)^v\binom{j+v}{v}.
\end{equation}
Moreover,
\[
(-1)^a\mathcal C_j(a)=[v^a]\frac1{(1-v^2)(1-v)^j}.
\]
This identity follows by multiplying the generating series
$\sum_{v\ge0}\binom{j+v}{v}z^v=(1-z)^{-j-1}$ by $1/(1+z)$.
For $j\ge1$ the displayed coefficient is strictly positive;
for $j=0$ it is $1$ when $a$ is even and $0$ when $a$ is odd.
Also $u_r=l_r$ has a pole of order $2$ with leading coefficient $1$,
while $V$ has order at most $2$. Consequently
\[
su_r-V=-\epsilon^{-3}+O(\epsilon^{-2}).
\]
If $h\ge f$, the term $s^2(su_r-V)l_{e-f}$ from
\eqref{p6:last-boundary} has a unique pole of order $j+6$.
Its coefficient is nonzero by \eqref{p6:general-pole}; the other terms
have order at most $j+5$.

Suppose $h<f$ and write $h=ap+u$, $0\le u<p$,
$\delta=\mathbf1_{u+d\ge p}$.
Only $s^2(su_r-V)l_{e-f}$ and the terms with $i\le a$ in the convolution
can reach pole order $j+5$. Their total coefficient is
\begin{equation}\label{p6:last-pole}
(-1)^{j+1}\left(
 \mathcal C_{j-1}(a+1+\delta)
 +\sum_{\substack{0\le i\le a\\i\equiv\beta\ (2)}}
                (-1)^i\mathcal C_j(a-i)\right).
\end{equation}
The parity restriction comes from
$A_{\beta-i+1}(-1)=1$ exactly when $i\equiv\beta\pmod2$.
For $\delta=1$ the terms in parentheses all have sign $(-1)^a$.
The first is nonzero for $j\ge2$; if $j=1$ and it vanishes, then
$a$ is odd and at least $1$, and one of $i=0,1$ supplies a positive
term after removing this sign. Hence $Q\ne0$.

It remains to consider $h<f$ and $\delta=0$.
First assume $r\ge3p$. The following lowest terms at $x=0$ follow from
a formal power-series identity:
\begin{equation}\label{p6:tail}
l_n=\frac1{1+x}
\sum_{\substack{a,b\ge0\\ap+br>n}}\binom{a+b}{a}x^a z_0^b.
\end{equation}
Indeed the unrestricted sum is $(1-x-z_0)^{-1}=1+x$,
which transforms \eqref{p6:lgen} into \eqref{p6:tail}.
Since $z_0=-x^2+O(x^3)$, a pair $(a,b)$ has smallest degree $a+2b$.
For $n=jr+h$, the minimal pairs and resulting terms are
\begin{equation}\label{p6:minimum}
l_{jr+h}\sim\begin{cases}
(-1)^j(j+1)x^{2j+1},&0\le h<p,\\
(-1)^j\dfrac{j(j+3)}2x^{2j+2},&p\le h<2p,\ j\ge1,\\
(-1)^{j+1}x^{2j+2},&2p\le h<r.
\end{cases}
\end{equation}
The pairs are respectively $(1,j)$;
$(2,j),(0,j+1)$; and $(0,j+1)$.
For $b=j-t$, $t\ge1$, a path of degree at most $2j+2$ reaches at most
$jr+(2-t)p$, which cannot exceed a target in the middle or final interval.
The analogous bound at degree $2j+1$ is $jr+(1-t)p$.
Thus there are no omitted lowest-degree paths, even at $r=3p$.
For $j=0$ the middle interval is identically zero and is treated as such.

The early values give
\[
u_r=-2x^3+O(x^4),\quad V=-x^3+O(x^4),\quad
su_r-V=x^3+O(x^4),\quad sV=-x^4+O(x^5).
\]
Let $\kappa_j=j(j+3)/2$ and $I=\mathbf1_{\beta\ge2}$.
Applying \eqref{p6:minimum} to \eqref{p6:last-boundary} and then
\eqref{p6:Q}, the first nonzero coefficient of $Q$ is
\begin{center}
\begin{tabular}{cll}
\toprule
$a=\lfloor h/p\rfloor$&Degree&Coefficient\\
\midrule
$0$&$2j+5$&$(-1)^j(j+1)$\\
$1$&$2j+6$&$(-1)^j(\kappa_j-1+I)$\\
$a\ge2$&$2j+6$&$(-1)^{j+1}$\\
\bottomrule
\end{tabular}
\end{center}
Here are the convolution cancellations giving the table.
For $a=0$, $u_{k-r}$ begins with
$(-1)^j(j+1)x^{2j+2}$; the coefficient of $x^{2j+3}$ in $u_{k-q}$ is
$(-1)^j(-(j+2)+(j+1)+1)=0$, from its linear term and $i=0,1$.
The middle term of $Q$ has larger degree.
For $a=1$, the leading coefficients of $u_{k-r}$ and $u_{e+p}$ are
$(-1)^j(\kappa_j-1)$ at degree $2j+3$ and
$(-1)^{j+1}$ at degree $2j+2$.
The coefficient of $x^{2j+4}$ in $u_{k-q}$ is
\[
(-1)^j\left(-\frac{(j+1)(j+4)}2+\kappa_j+(j+1)+I\right)
 =(-1)^j(I-1).
\]
Its four terms come from the linear part and $i=0,1,2$, with $i=2$
present exactly when $\beta\ge2$.
For $a\ge2$, $u_{k-r}$ has coefficient $2(-1)^{j+1}$ at degree
$2j+3$, $u_{e+p}$ has coefficient $(-1)^{j+1}$ at degree $2j+2$,
and the linear term and $i=0$ term in $u_{k-q}$ cancel at degree $2j+4$.
To bound all remaining indices, when $i>a$ the residual position after
crossing one $r$ block is at least
\[
r+(a-i)p+u\ge(a+1)p+b+d+u>(a+1)p.
\]
Including the factor $x^i$ puts every unlisted term strictly above the
orders just used. The indices $i\le a$ follow directly from
\eqref{p6:minimum}. Every coefficient in the table is nonzero for $j\ge1$.

Finally take $r<3p$. Write $r=2p+\rho$, where $d<\rho<p$;
then $\beta=1$, $V=0$, $u_r=-xs^2$, and $h<f$ forces $a=0$ or $1$.
For $\delta=0$, the parentheses in \eqref{p6:last-pole} are
$-(j-1)$ when $a=0$, and $j(j-1)/2$ when $a=1$.
This proves nonvanishing for $j\ge2$.
For $j=1$, \eqref{p6:last-boundary} simplifies \eqref{p6:Q} to
\[
Q=xs^2J,\qquad
J=l_{e+r-p}-s l_{e+q}+s^2l_{e-p}-s^3l_{e-f}.
\]
Put $\alpha=\mathbf1_{\rho+u\ge p}$.
When $a=0$, $l_{e-f}=l_{p+u+d}=0$.
The first term of $J$ has pole order at most $2$; the next two
contribute $-1$ and $-\alpha$ to the pole of order $3$.
Thus $[\epsilon^{-5}]Q=1+\alpha\ne0$.
When $a=1$, $h<f$ gives $u<\rho-d$.
The first two terms of $J$ contribute $-1$ and $2$ at order $3$.
Also $l_{e-f}=z_0$ and $l_{e-p}=l_{r+u}=z_0(s+\alpha x)$, whence
\[
s^2l_{e-p}-s^3l_{e-f}=\alpha xz_0s^2=-\alpha x^2s^3.
\]
Its order-$3$ coefficient is $\alpha$.
Consequently $[\epsilon^{-5}]Q=-(1+\alpha)\ne0$.
This completes $e\ge r$ and the last parameter region.

The alternatives treated above exhaust the complement of
\eqref{p6:good}: first $r<2p$; then $r\ge2p$ with $k<p+q+r$;
and, for $k>p+q+r$, the regions $r<p+q$, $r>p+q$ with $q\ge2p$,
and $r>p+q$ with $q<2p$.
In each case \eqref{p6:window} has a nonpolynomial term by index $2k+p$.
The discussion following \eqref{p6:window} proves the denominator
assertion and finishes Theorem~\ref{p6:classification}.


\begin{thebibliography}{99}
\raggedright

\bibitem{BMPW}
M. Bousquet-M\'elou, J. Propp, and J. West,
\emph{Perfect matchings for the three-term Gale--Robinson sequences},
Electron. J. Combin. \textbf{16} (2009), no.~1, R125.
\href{https://doi.org/10.37236/214}{doi:10.37236/214}.

\bibitem{CarrollSpeyer}
G. D. Carroll and D. E. Speyer,
\emph{The cube recurrence},
Electron. J. Combin. \textbf{11} (2004), no.~1, R73.
\href{https://arxiv.org/abs/math/0403417}{arXiv:math/0403417}.

\bibitem{EverestMcLarenWard}
G. Everest, G. McLaren, and T. Ward,
\emph{Primitive divisors of elliptic divisibility sequences},
J. Number Theory \textbf{118} (2006), 71--89.
\href{https://doi.org/10.1016/j.jnt.2005.08.002}{doi:10.1016/j.jnt.2005.08.002}.

\bibitem{FZLaurent}
S. Fomin and A. Zelevinsky,
\emph{The Laurent phenomenon},
Adv. Appl. Math. \textbf{28} (2002), 119--144.
\href{https://doi.org/10.1006/aama.2001.0770}{doi:10.1006/aama.2001.0770}.

\bibitem{Gale}
D. Gale,
\emph{The strange and surprising saga of the Somos sequences},
Math. Intelligencer \textbf{13} (1991), no.~1, 40--42.
\href{https://doi.org/10.1007/BF03024070}{doi:10.1007/BF03024070}.

\bibitem{GaleUpdate}
D. Gale,
\emph{Somos sequence update},
Math. Intelligencer \textbf{13} (1991), no.~4, 49--50.
\href{https://doi.org/10.1007/BF03028343}{doi:10.1007/BF03028343}.

\bibitem{Hone}
A. N. W. Hone,
\emph{Elliptic curves and quadratic recurrence sequences},
Bull. London Math. Soc. \textbf{37} (2005), 161--171.
\href{https://doi.org/10.1112/S0024609304004163}{doi:10.1112/S0024609304004163};
corrigendum, \textbf{38} (2006), no.~5, 741--742.
\href{https://doi.org/10.1112/S0024609306018844}{doi:10.1112/S0024609306018844}.

\bibitem{HKW}
A. N. W. Hone, T. E. Kouloukas, and C. Ward,
\emph{On reductions of the Hirota--Miwa equation},
SIGMA \textbf{13} (2017), 057, 17 pp.
\href{https://doi.org/10.3842/SIGMA.2017.057}{doi:10.3842/SIGMA.2017.057}.

\bibitem{HoneSwart}
A. N. W. Hone and C. Swart,
\emph{Integrality and the Laurent phenomenon for Somos 4 and Somos 5 sequences},
Math. Proc. Cambridge Philos. Soc. \textbf{145} (2008), 65--85.
\href{https://doi.org/10.1017/S030500410800114X}{doi:10.1017/S030500410800114X}.

\bibitem{JonesRouse}
R. Jones and J. Rouse,
\emph{Galois theory of iterated endomorphisms},
Proc. London Math. Soc. (3) \textbf{100} (2010), 763--794.
\href{https://doi.org/10.1112/plms/pdp051}{doi:10.1112/plms/pdp051}.

\bibitem{Malouf}
J. L. Malouf,
\emph{An integer sequence from a rational recursion},
Discrete Math. \textbf{110} (1992), 257--261.
\href{https://doi.org/10.1016/0012-365X(92)90714-Q}{doi:10.1016/0012-365X(92)90714-Q}.

\bibitem{OEIS030127}
OEIS Foundation,
\emph{A030127: Term at which \(n\)-Somos sequence first becomes nonintegral},
comments by P. D. Hanna (2004) and M. Somos (2014),
\url{https://oeis.org/A030127}, accessed 18 November 2026.

\bibitem{OEIS101591}
OEIS Foundation,
\emph{A101591: Indices \(k\geq8\) designating the \(k\)-Somos sequences
that first become nonintegral at odd-indexed terms},
P. D. Hanna (2004),
\url{https://oeis.org/A101591}, accessed 18 November 2026.

\bibitem{Propp}
J. Propp,
\emph{A bare-bones chronology of Somos sequences},
July 2006,
\url{https://faculty.uml.edu/jpropp/somos/chronology.html}.

\bibitem{Robinson}
R. M. Robinson,
\emph{Periodicity of Somos sequences},
Proc. Amer. Math. Soc. \textbf{116} (1992), 613--619.
\href{https://doi.org/10.1090/S0002-9939-1992-1140672-5}{doi:10.1090/S0002-9939-1992-1140672-5}.

\bibitem{Silverman}
J. H. Silverman,
\emph{The Arithmetic of Elliptic Curves},
second ed., Graduate Texts in Mathematics, vol.~106,
Springer, Dordrecht, 2009.

\bibitem{SomosProblem}
M. Somos,
\emph{Problem 1470},
Crux Math. \textbf{15} (1989), 208.

\bibitem{SomosHistory}
M. Somos,
\emph{Brief history of the Somos sequence problem},
7 May 1990, updated 30 October 1994,
\url{https://faculty.uml.edu/jpropp/somos/history.txt}.

\bibitem{SomosRefined}
M. Somos,
\emph{The refined Gale--Robinson polynomial sequence conjecture},
11 April 1999, updated 7 September 2022,
\url{https://grail.eecs.csuohio.edu/~somos/robinson.html}.

\bibitem{Speyer}
D. E. Speyer,
\emph{Perfect matchings and the octahedron recurrence},
J. Algebraic Combin. \textbf{25} (2007), 309--348.
\href{https://arxiv.org/abs/math/0402452}{arXiv:math/0402452}.

\bibitem{Stanley}
R. P. Stanley,
\emph{Bijective proof problems},
18 August 2009,
\url{https://math.mit.edu/~rstan/bij.pdf}.

\bibitem{Swart}
C. S. Swart,
\emph{Elliptic curves and related sequences},
Ph.D. thesis, Royal Holloway, University of London, 2003.

\bibitem{Uchida}
Y. Uchida,
\emph{Valuations of Somos 4 sequences and canonical local heights on elliptic curves},
Math. Proc. Cambridge Philos. Soc. \textbf{150} (2011), 385--397.
\href{https://doi.org/10.1017/S030500411000068X}{doi:10.1017/S030500411000068X}.

\bibitem{Kamp}
P. H. van der Kamp,
\emph{Somos-4 and Somos-5 are arithmetic divisibility sequences},
J. Difference Equations Appl. \textbf{22} (2016), no.~4, 570--580,
corrected version.
\href{https://doi.org/10.1080/10236198.2015.1113272}{doi:10.1080/10236198.2015.1113272};
erratum \href{https://doi.org/10.1080/10236198.2016.1193956}{doi:10.1080/10236198.2016.1193956}.

\bibitem{WardRepetition}
M. Ward,
\emph{The law of repetition of primes in an elliptic divisibility sequence},
Duke Math. J. \textbf{15} (1948), 941--946.

\bibitem{WardMemoir}
M. Ward,
\emph{Memoir on elliptic divisibility sequences},
Amer. J. Math. \textbf{70} (1948), 31--74.

\end{thebibliography}
\end{document}